\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{graphicx}
\usepackage{xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc,positioning}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Rohrlich's (2013) Density Question for Self-Dual Artin Representations Has an Affirmative Answer},
  pdfauthor={Dave Goel}
}

\setlist[enumerate]{leftmargin=2em,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=3pt}

\newtheoremstyle{breakheading}%
  {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}{\itshape}{}{\bfseries}{.}{\newline}%
  {\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{breakheading}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Sw}{Sw}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\fc}{\mathfrak{c}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\N}{\mathrm{N}}
\newcommand{\drd}{d_{\mathrm{rd}}}
\newcommand{\Airr}{A_{\mathrm{irr}}}
\newcommand{\Sirr}{S_{\mathrm{irr}}}

\title[Rohrlich's Density Question for Self-Dual Artin Representations]{Rohrlich's (2013) Density Question for Self-Dual Artin Representations Has an Affirmative Answer}

\author{Dave Goel}


\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 12, 2026. This version: December 12, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We answer David Rohrlich's (2013) density question in the affirmative: for every fixed number field and every fixed positive dimension, the proportion of Artin representations that are self-dual decays to zero with an explicit, dimension-independent power saving as the conductor norm grows. The same power saving holds among irreducible representations, among distinct absolute Artin $L$-series, and for the exceptions to being uniquely monomial (admitting a unique transitive system of lines). Building on recent preprints on the bounded-degree truncated Vojta inequality and the extended Riemann hypothesis for Dedekind zeta functions, we first derive subpolynomial multiplicity of number-field discriminants---and fixed-ramification field bounds---directly from the truncated Vojta inequality via a multi-field translated-box construction. Combining this estimate with a local determinant count and a ray-class construction over smooth-predecessor primes yields the power-saving density theorems.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Rohrlich's question and main results}\label{subsec:intro-main}

A broad heuristic in arithmetic geometry predicts that essentially self-dual motives---and, in particular, self-dual $L$-functions, whose functional equations carry real root numbers equal to $\pm 1$---should form a vanishing proportion of all motives and $L$-functions (see~\cite[p.~455]{Roh13} and~\cite[p.~425]{Kar17}). Zero-dimensional Artin motives provide the sharpest concrete testbed for this expectation, because finiteness below a conductor cutoff holds unconditionally by a theorem of Anderson, Blasius, Coleman, and Zettler~\cite{ABCZ94}, whereas infinitely many finite linear groups $G \subset \GL_n(\C)$ compete at once when representations are ordered by Artin conductor.

Fix a number field $F$ of degree $b = [F:\Q]$ inside an algebraic closure $\Qbar$ of $\Q$, and write $G_F = \Gal(\Qbar/F)$ for its absolute Galois group. Fix an integer $n \ge 1$. An \emph{$n$-dimensional Artin representation} of $G_F$ is a continuous homomorphism $V : G_F \to \GL_n(\C)$. Since a sufficiently small neighborhood of the identity in $\GL_n(\C)$ contains no nontrivial subgroup, its preimage in $G_F$ contains an open subgroup; hence $V$ has finite image and is semisimple. Let $q(V) = \N_{F/\Q}(\ff(V))$ denote the absolute norm of the finite Artin conductor ideal of $V$, and let $V^\vee$ denote the contragredient (dual) representation. By~\cite{ABCZ94}, for each $X \ge 1$ there are only finitely many isomorphism classes of $n$-dimensional Artin representations of $G_F$ with $q(V) \le X$.

Count isomorphism classes with no restriction on the finite image group, including direct sums:
\begin{align*}
  A(X) &:= \#\bigl\{ [V] : \dim V = n,\; q(V) \le X \bigr\}, \\
  S(X) &:= \#\bigl\{ [V] : \dim V = n,\; V \cong V^\vee,\; q(V) \le X \bigr\}, \\
  \Airr(X) &:= \#\bigl\{ [V] \text{ irreducible} : \dim V = n,\; q(V) \le X \bigr\}, \\
  \Sirr(X) &:= \#\bigl\{ [V] \text{ irreducible} : \dim V = n,\; V \cong V^\vee,\; q(V) \le X \bigr\}.
\end{align*}
\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  >=Latex,
  font=\small,
  prior/.style={fill=green!18!white, draw=green!45!black, line width=0.65pt},
  newreg/.style={fill=green!38!white, postaction={pattern=north east lines, pattern color=green!55!black}, draw=green!50!black, line width=0.9pt},
  openreg/.style={fill=black!8!white, draw=black!45!white, dashed, line width=0.65pt}
]

\begin{scope}[yshift=7.0cm]
  \node[font=\bfseries\small, anchor=south] at (7.2, 4.78)
    {BEFORE \textup{(Prior unconditional: Taylor 1984; Rohrlich 2013, 2015; Ambrose 2014; Karnataki 2017)}};

  \fill[black!8!white] (0, 3.0) rectangle (3.0, 4.6);
  \fill[black!8!white] (3.0, 1.0) rectangle (14.4, 4.6);
  \draw[black!45!white, dashed, line width=0.7pt]
    (0, 3.0) -- (0, 4.6) -- (14.4, 4.6) -- (14.4, 1.0) -- (3.0, 1.0) -- (3.0, 3.0) -- cycle;

  \filldraw[prior] (0, 0) rectangle (14.4, 1.0);
  \filldraw[prior] (0, 1.0) rectangle (3.0, 2.0);
  \filldraw[prior] (0, 2.0) rectangle (3.0, 3.0);

  \foreach \x in {3.0, 5.8, 8.6, 11.4} {
    \draw[black!22, dotted] (\x, 0) -- (\x, 4.6);
  }
  \foreach \y in {1.0, 2.0, 3.0, 3.8} {
    \draw[black!22, dotted] (0, \y) -- (14.4, \y);
  }

  \node[align=center, font=\scriptsize, text=green!32!black] at (1.5, 0.5)
    {\textbf{Proved} ($\Q, n=1$)\\$\sim \pi^2/(3X)$ (2013)};
  \node[align=center, font=\scriptsize, text=green!32!black] at (8.7, 0.5)
    {\textbf{Proved:} $S/A \to 0$ for $n = 1,\, F \neq \Q$ \textup{(Rohrlich 2013; Taylor 1984)}\\
     \textup{and real quad.\ power saving via Ambrose (2014)}};
  \draw[green!45!black, line width=0.55pt] (3.0, 0) -- (3.0, 1.0);
  \node[align=center, font=\scriptsize, text=green!32!black] at (1.5, 1.5)
    {\textbf{Proved} ($\Q,\, n=2$)\\Rohrlich (2013, 2015)};
  \node[align=center, font=\scriptsize, text=green!32!black] at (1.5, 2.5)
    {\textbf{Proved} ($\Q,\, n=3$)\\Karnataki (2017)};

  \node[align=center, font=\normalsize, text=black!70] at (8.7, 3.25)
    {\textbf{\Large ?}\quad \textbf{OPEN for all $n \ge 4$ over $\Q$ and all $n \ge 2$ over $F \neq \Q$}};
  \node[align=center, font=\footnotesize, text=black!60] at (8.7, 2.15)
    {Rohrlich (2013, p.~456): his argument did not settle $n \ge 4$\\
     even under Malle's conjecture;\\
     all, irreducible, and distinct $L$-series densities remained open};

  \draw[->, thick] (0, 0) -- (14.8, 0);
  \draw[->, thick] (0, 0) -- (0, 4.85);
  \foreach \x/\lbl in {1.5/{$1$ ($\Q$)}, 4.4/{$2$}, 7.2/{$3$}, 10.0/{$4$}, 12.9/{$b \ge 5\;\cdots$}} {
    \draw (\x, 0) -- (\x, -0.10);
    \node[below, font=\footnotesize] at (\x, -0.12) {\lbl};
  }
  \foreach \y/\lbl in {0.5/{$1$}, 1.5/{$2$}, 2.5/{$3$}, 3.4/{$4$}, 4.2/{$n \ge 5$}} {
    \draw (0, \y) -- (-0.10, \y);
    \node[left, font=\footnotesize] at (-0.12, \y) {\lbl};
  }
  \node[rotate=90, anchor=south, font=\footnotesize\bfseries] at (-1.25, 2.3) {Dimension $n$};
\end{scope}

\draw[->, line width=1.6pt, green!45!black] (4.0, 6.28) -- (4.0, 5.52)
  node[midway, right=7pt, font=\footnotesize, text=green!38!black, align=left]
  {\textbf{This Paper} \textup{(Theorem~\ref{thm:density}; based on recent preprints}\\
   \textup{on truncated Vojta~\cite{OAI-Vojta} \& Dedekind ERH~\cite{OAI-ERH})}};

\begin{scope}[yshift=0cm]
  \node[font=\bfseries\normalsize, anchor=south] at (7.2, 4.78)
    {AFTER \textup{(Theorem~\ref{thm:density}: Resolved for Every $F$ and Every $n \ge 1$, via Preprints~\cite{OAI-Vojta,OAI-ERH})}};

  \fill[newreg] (0, 3.0) -- (0, 4.6) -- (14.4, 4.6) -- (14.4, 1.0) -- (3.0, 1.0) -- (3.0, 3.0) -- cycle;

  \filldraw[prior] (0, 0) rectangle (3.0, 1.0);
  \filldraw[prior] (3.0, 0) rectangle (14.4, 1.0);
  \filldraw[prior] (0, 1.0) rectangle (3.0, 2.0);
  \filldraw[prior] (0, 2.0) rectangle (3.0, 3.0);

  \foreach \x in {3.0, 5.8, 8.6, 11.4} {
    \draw[black!22, dotted] (\x, 0) -- (\x, 4.6);
  }
  \foreach \y in {1.0, 2.0, 3.0, 3.8} {
    \draw[black!22, dotted] (0, \y) -- (14.4, \y);
  }

  \node[align=center, font=\scriptsize, text=green!32!black] at (1.5, 0.5)
    {\textbf{Prior} (2013)\\uncond.\ $\sim \pi^2/(3X)$};
  \node[align=center, font=\scriptsize, text=green!32!black] at (8.7, 0.5)
    {\textbf{Prior} ($n=1,\, F\neq\Q$): $S/A \to 0$ \textup{(+ real quad.\ $X^{-c}$)}\\
     + \textbf{NEW:} uniform $X^{-c}$ for every $F$ \& distinct $L$-series};
  \node[align=center, font=\scriptsize, text=green!32!black] at (1.5, 1.5)
    {\textbf{Prior} (2013, 2015)\\[-1pt]{\tiny + \textbf{NEW} $S \ll X^{3/2+\varepsilon}$}};
  \node[align=center, font=\scriptsize, text=green!32!black] at (1.5, 2.5)
    {\textbf{Prior} (2017)\\[-2pt]{\tiny + \textbf{NEW} irr.,}\\[-2pt]{\tiny $S \ll X^{3/2+\varepsilon}$}};

  \node[fill=white, fill opacity=0.95, text opacity=1, draw=green!45!black, line width=0.85pt,
        rounded corners=2pt, inner sep=5pt, text width=9.8cm, align=center] at (8.7, 2.82)
    {\footnotesize\textbf{NEW \textup{(Theorem~\ref{thm:density})}: All open $(F,n)$ settled with power saving}\\[3pt]
     $\dfrac{S(X)}{A(X)} \ll_{F,n,c} X^{-c} \qquad\text{and}\qquad \dfrac{\Sirr(X)}{\Airr(X)} \ll_{F,n,c} X^{-c}$\\[3pt]
     \scriptsize for every $0 < c < \dfrac{1}{100b}$ \textup{(independent of $n$)}\\[1pt]
     \scriptsize same saving for distinct absolute Artin \mbox{$L$-series} \& uniquely monomial irreducibles};

  \draw[->, thick] (0, 0) -- (14.8, 0);
  \draw[->, thick] (0, 0) -- (0, 4.85);
  \foreach \x/\lbl/\expcap in {
    1.5/{$1$ ($\Q$)}/{$c < \frac{1}{100}$},
    4.4/{$2$}/{$c < \frac{1}{200}$},
    7.2/{$3$}/{$c < \frac{1}{300}$},
    10.0/{$4$}/{$c < \frac{1}{400}$},
    12.9/{$b \ge 5\;\cdots$}/{$c < \frac{1}{100b}$}%
  } {
    \draw (\x, 0) -- (\x, -0.10);
    \node[below, font=\footnotesize] at (\x, -0.12) {\lbl};
    \node[below, font=\scriptsize, text=green!38!black] at (\x, -0.58) {\expcap};
  }
  \foreach \y/\lbl in {0.5/{$1$}, 1.5/{$2$}, 2.5/{$3$}, 3.4/{$4$}, 4.2/{$n \ge 5$}} {
    \draw (0, \y) -- (-0.10, \y);
    \node[left, font=\footnotesize] at (-0.12, \y) {\lbl};
  }
  \node[rotate=90, anchor=south, font=\footnotesize\bfseries] at (-1.25, 2.3) {Dimension $n$};
  \node[font=\small\bfseries] at (7.2, -1.52) {Number field degree $b = [F:\Q]$ \textup{(with dimension-independent exponent ceiling $\frac{1}{100b}$)}};
\end{scope}

\begin{scope}[yshift=-2.30cm, xshift=0.05cm]
  \filldraw[prior] (0, 0) rectangle (0.52, 0.28);
  \node[right, font=\scriptsize] at (0.64, 0.14) {Previously proved (unconditional)};

  \filldraw[newreg] (5.85, 0) rectangle (6.37, 0.28);
  \node[right, font=\scriptsize] at (6.49, 0.14) {\textbf{NEW} in this paper (power saving $X^{-c}$)};

  \filldraw[openreg] (12.45, 0) rectangle (12.97, 0.28);
  \node[right, font=\scriptsize] at (13.09, 0.14) {Open (?)};
\end{scope}
\end{tikzpicture}%
}
\caption{Before-and-after resolution of Rohrlich's (2013) density question across the parameter plane $(b = [F:\Q],\, n = \dim V)$. Top: prior unconditional results (pale green) established $S(X)/A(X) \sim \pi^2/(3X)$ for $(\Q, n=1)$~\cite{Roh13} (and $\asymp_F X^{-1}$ for imaginary quadratic $F$), $S(X)/A(X) \to 0$ for $n=1$ over general $F$~\cite{Roh13,Tay84} (with a power saving for real quadratic $F$ from Ambrose~\cite[Theorems~7.1 and~7.2(i)]{Amb14} and Taylor~\cite{Tay84}), unconditional power savings for $(\Q, n=2)$ (overall and irreducible via~\cite{Roh13,Roh15}), and an unconditional power saving on $S/A$ for $(\Q, n=3)$~\cite{Kar17}, leaving every $n \ge 4$ over $\Q$ and every $n \ge 2$ over $F \neq \Q$ open (grey). Bottom: building on the recent preprints on bounded-degree truncated Vojta~\cite{OAI-Vojta} and Dedekind ERH~\cite{OAI-ERH}, Theorem~\ref{thm:density} resolves every previously open $(F,n)$ with an explicit uniform, dimension-independent power saving $X^{-c}$ ($0 < c < 1/(100b)$) for all representations, irreducibles, distinct absolute Artin $L$-series, and unique monomiality across every number field $F$ of arbitrary unit rank, while also sharpening $S(X)$ to $O(X^{3/2+\varepsilon})$ for $(\Q, n \in \{2,3\})$ and settling irreducibles for $(\Q, n=3)$.}
\label{fig:before-after}
\end{figure}

In~\cite[pp.~455--456]{Roh13}, David Rohrlich asked whether self-dual Artin representations have density zero, that is, whether
\[
  \lim_{X \to \infty} \frac{S(X)}{A(X)} = 0.
\]
Rohrlich~\cite{Roh13} answered this question unconditionally for $n = 1$ over any number field $F$ (with $S(X)/A(X) \sim \pi^2/(3X)$ over $F = \Q$~\cite[p.~456]{Roh13}, $S(X)/A(X) \asymp_F X^{-1}$ for imaginary quadratic $F$, and $S(X)/A(X) \to 0$ via a theorem of M.~J.~Taylor~\cite{Tay84} when $F$ has infinite unit group) and for $n = 2$ over $F = \Q$ (obtaining $S(X) = O(X^{2-\gamma})$ for every $\gamma < 1/60$ alongside $A(X) \gg X^2\log X$, which combined with~\cite[Theorem~1]{Roh15} also yields $\Sirr(X)/\Airr(X) \ll_\gamma X^{-\gamma}$ unconditionally). He further showed that $F = \Q$, $n = 3$ would follow from Malle's conjecture~\cite{Mal02,Mal04} on counting Galois extensions, while observing explicitly~\cite[p.~456]{Roh13} that his argument did not settle $n \ge 4$ over $\Q$ even under Malle's conjecture, and over general number fields $F$ only $n = 1$ was known. Subsequently, Karnataki~\cite{Kar17} (with an appendix by Rohrlich) settled $F = \Q$, $n = 3$ unconditionally with a power saving on $S(X)/A(X)$, while Ambrose~\cite{Amb14} developed a shifted-prime approach to Rohrlich's problem (whose Theorems~7.1 and~7.2(i), combined with Taylor's $S(X) = O_F(X)$~\cite{Tay84}, already yield an unconditional power saving for $n = 1$ over real quadratic fields). \begin{table}[t!]
\centering
\caption{Summary of prior results and main theorems of this paper.}
\label{tab:comparison}
\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
\textbf{Problem} & \textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
Rohrlich's (2013) density question ($S(X)/A(X) \to 0$) &
Unconditionally proved with power saving for $(\Q, n=1)$ ($\sim \pi^2/(3X)$) and imag.\ quad.\ $n=1$ ($\asymp X^{-1}$)~\cite{Roh13}, real quad.\ $n=1$ (via~\cite[Thms.~7.1--7.2(i)]{Amb14} and~\cite{Tay84}), $(\Q, n=2)$ ($\gamma < 1/60$, overall \& irr.\ via~\cite{Roh13,Roh15}), and $(\Q, n=3)$ ($S/A$ only)~\cite{Kar17}, and with $S/A \to 0$ for $n=1$, general $F$~\cite{Roh13,Tay84}. Open for all $n \ge 4$ over $\Q$ and all $n \ge 2$ over $F \neq \Q$~\cite[p.~456]{Roh13}. &
\textbf{Theorem~\ref{thm:density}:} Uniform bound $S(X)/A(X) \ll_{F,n,c} X^{-c}$ and $\Sirr(X)/\Airr(X) \ll_{F,n,c} X^{-c}$ for every fixed $F$ (arbitrary unit rank), every $n \ge 1$, and $0 < c < 1/(100[F:\Q])$ (dimension-independent exponent; all image groups, including direct sums), based on the recent truncated Vojta~\cite{OAI-Vojta} and Dedekind ERH~\cite{OAI-ERH} preprints. \\
\midrule
Distinct absolute Artin $L$-series \& generic monomiality &
Rohrlich~\cite[p.~455]{Roh13} noted equivalence between $L$-series and representation counts is not \emph{a priori} clear over $F \neq \Q$; no density bound for $S^{\cL}(X)/A^{\cL}(X)$ over $F \neq \Q$ or generic line-system uniqueness in general $(F,n)$. &
\textbf{Theorems~\ref{thm:density} and~\ref{thm:upper}:} The same power saving $X^{-c}$ holds for $S^{\cL}(X)/A^{\cL}(X)$ and $\Sirr^{\cL}(X)/\Airr^{\cL}(X)$ (from~\cite{OAI-Vojta,OAI-ERH}), and all but a fraction $O_{F,n,c}(X^{-c})$ of irreducibles admit a unique transitive system of lines (upper bound from~\cite{OAI-Vojta} alone). \\
\midrule
Fixed-ramification field counting \& discriminant multiplicity &
Unconditionally open in general degree $d_0$ (see Duke~\cite{Duk98}, Malle~\cite{Mal02,Mal04}, Ellenberg--Venkatesh~\cite{EV06,EV07}, and Kl\"uners--Wang~\cite{KW22} for nilpotent cases and equivalences). Alp\"oge's statement archive~\cite{Alp26} announces a stronger explicit bound (proofs not yet public), used as input in~\cite{Goe26,Mau26}; no direct deduction from truncated Vojta~\cite{Voj87,Voj98} was available in the literature. &
\textbf{Theorem~\ref{thm:fields} \& Corollary~\ref{cor:field-conseq}:} Direct qualitative deduction of $O_{d_0,\varepsilon}(M^\varepsilon)$ fixed-ramification field counts from the recent truncated Vojta preprint~\cite{OAI-Vojta} alone (no zeta-zero input; no explicit tower constants), yielding discriminant multiplicity, Malle-type upper bounds, and $|\Cl(K)[\ell]| \ll \Delta^\varepsilon$ as standard consequences. \\
\bottomrule
\end{tabular}
\end{table}

Rohrlich also remarked~\cite[p.~455]{Roh13} that replacing Artin $L$-functions by the underlying representations is tidier, although not \emph{a priori} equivalent, because non-isomorphic representations over a number field $F \neq \Q$ can share the same absolute Artin $L$-series $L(s,V)$.

To address both formulations simultaneously, write $A^{\cL}(X)$ and $\Airr^{\cL}(X)$ for the counts of distinct absolute Artin $L$-series $L(s,V)$ arising from all (respectively irreducible) $n$-dimensional Artin representations of $G_F$ with $q(V) \le X$, and write $S^{\cL}(X)$ and $\Sirr^{\cL}(X)$ for the subsets satisfying $L(s,V) = L(s,V^\vee)$. (As shown in Section~\ref{sec:densities}, both $q(V)$ and $L(s,V^\vee)$ are uniquely determined by $L(s,V)$ for fixed $F$ and $n$, so these counts are well defined.)

Our main theorem resolves Rohrlich's density question over every fixed number field and every fixed dimension, with an explicit dimension-independent power saving, both for representations and for distinct absolute Artin $L$-series.

\begin{theorem}[Main Density Theorem]\label{thm:density}
Let $F$ be a number field of degree $b = [F:\Q]$, and let $n \ge 1$ be an integer. Assume the bounded-degree truncated Vojta inequality \textup{(}Input~A, Section~\ref{sec:inputs}\textup{)} and the extended Riemann hypothesis for Dedekind zeta functions over the cyclotomic extensions $F(\zeta_\ell)$ for sufficiently large primes $\ell$ \textup{(}Input~B, Section~\ref{sec:inputs}\textup{)}. Then for every real number $0 < c < \frac{1}{100b}$ and all sufficiently large $X$,
\begin{equation}\label{eq:density-rep}
  \frac{S(X)}{A(X)} \ll_{F,n,c} X^{-c}
  \qquad\text{and}\qquad
  \frac{\Sirr(X)}{\Airr(X)} \ll_{F,n,c} X^{-c}.
\end{equation}
The same power-saving bounds hold for distinct absolute Artin $L$-series:
\begin{equation}\label{eq:density-L}
  \frac{S^{\cL}(X)}{A^{\cL}(X)} \ll_{F,n,c} X^{-c}
  \qquad\text{and}\qquad
  \frac{\Sirr^{\cL}(X)}{\Airr^{\cL}(X)} \ll_{F,n,c} X^{-c}.
\end{equation}
Moreover, the proportion of irreducible $n$-dimensional Artin representations of $G_F$ with $q(V) \le X$ that fail to admit a unique transitive system of lines is $O_{F,n,c}(X^{-c})$; in particular, all but a fraction $O_{F,n,c}(X^{-c})$ of irreducibles are monomial with a unique line decomposition.
\end{theorem}

The exponent $c$ in Theorem~\ref{thm:density} depends only on the base degree $b = [F:\Q]$ and is independent of the representation dimension $n$; the implied constants and the threshold for $X$ may depend on $F, n, c$. The proof rests on two recent unrefereed preprints released on December~12, 2026~\cite{OAI-Vojta,OAI-ERH}, whose relevant theorem statements are recalled precisely in Section~\ref{sec:inputs}. All proofs in this paper establish the deductions from those stated results; we do not independently verify the proofs inside~\cite{OAI-Vojta,OAI-ERH}, and we require no general Artin holomorphy theorem.

Figure~\ref{fig:before-after} visualizes the advance across the full $([F:\Q], n)$ parameter plane, and Table~\ref{tab:comparison} summarizes the before-and-after state across all three fronts of the paper.

\subsection{Three pillars of the proof}\label{subsec:intro-pillars}

Theorem~\ref{thm:density} follows by combining three main theorems whose arithmetic and analytic hypotheses are separated: Theorem~\ref{thm:fields} depends solely on Input~A, Theorem~\ref{thm:upper} depends solely on Theorem~\ref{thm:fields}, and Theorem~\ref{thm:lower} depends solely on Input~B.

First, in Section~\ref{sec:part1}, we deduce subpolynomial fixed-ramification field counting directly from the bounded-degree truncated Vojta inequality~\cite{Voj87,Voj98,OAI-Vojta}, without any hypothesis on zeta zeros.

\begin{theorem}[Fixed-ramification field counting]\label{thm:fields}
Assume the bounded-degree truncated Vojta inequality \textup{(}Input~A, Section~\ref{sec:inputs}\textup{)} for points of bounded degree on projective log resolutions of hyperplane arrangements. Then for every integer $d_0 \ge 1$ and every $\varepsilon > 0$, the number of degree-$d_0$ subfields of $\Qbar$ unramified at every rational prime outside the prime divisors of a positive integer $M$ is
\[
  O_{d_0,\varepsilon}(M^\varepsilon).
\]
\end{theorem}

Alp\"oge's formal statement archive~\cite{Alp26} (whose proofs are not yet public) already announces a stronger explicit form of Theorem~\ref{thm:fields} with an explicit tower of constants; recent preprints by the author~\cite{Goe26} and Mausberg~\cite{Mau26} take that stronger estimate as an input, while Duke~\cite{Duk98}, Ellenberg and Venkatesh~\cite{EV06,EV07}, and Kl\"uners and Wang~\cite{KW22} study the discriminant multiplicity conjecture and its links to Malle's conjecture~\cite{Mal02,Mal04} and class-group $\ell$-torsion bounds. We do not claim first announcement of the field bound or an explicit tower of constants; our contribution in Theorem~\ref{thm:fields} is a direct, self-contained deduction of the qualitative bound from truncated Vojta alone.

\begin{corollary}\label{cor:field-conseq}
Under the hypothesis of Theorem~\ref{thm:fields}, the following hold for every fixed degree $d_0 \ge 1$ and every $\varepsilon > 0$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textup{(Discriminant multiplicity.)} The number of degree-$d_0$ subfields of $\Qbar$ with fixed absolute discriminant $\Delta$ is $O_{d_0,\varepsilon}(\Delta^\varepsilon)$, and the number with absolute discriminant at most $X$ is $O_{d_0,\varepsilon}(X^{1+\varepsilon})$.
  \item \textup{(Permutation-index Malle upper bound.)} If we restrict to degree-$d_0$ fields whose Galois closure acts on the $d_0$ embeddings so that every nonidentity element has index at least $a$, the number of such fields with absolute discriminant at most $X$ is $O_{d_0,\varepsilon}(X^{1/a+\varepsilon})$.
  \item \textup{(Class-group $\ell$-torsion.)} For every prime $\ell$ and every degree-$d_0$ number field $K$ of absolute discriminant $\Delta$, one has $|\Cl(K)[\ell]| \ll_{d_0,\ell,\varepsilon} \Delta^\varepsilon$.
\end{enumerate}
\end{corollary}

Second, in Section~\ref{sec:part2}, we use Theorem~\ref{thm:fields} alone---again with no analytic zero hypothesis---to bound all self-dual Artin representations and all irreducibles failing to have a unique transitive system of lines by $X^{3/2+\varepsilon}$.

\begin{theorem}[Conductor upper bound]\label{thm:upper}
Assume the fixed-ramification field bound of Theorem~\ref{thm:fields}. Fix a number field $F$ and an integer $n \ge 1$. Then for every $\varepsilon > 0$,
\begin{equation}\label{eq:upper-sd}
  S(X) \ll_{F,n,\varepsilon} X^{3/2+\varepsilon},
\end{equation}
counting all $n$-dimensional isomorphism classes including direct sums. The same upper bound $O_{F,n,\varepsilon}(X^{3/2+\varepsilon})$ holds for the number of irreducible $n$-dimensional Artin representations of $G_F$ with $q(V) \le X$ that fail to admit a unique transitive system of lines \textup{(}meaning an unordered set of one-dimensional subspaces whose direct sum is $V$ and which $G_F$ permutes transitively\textup{)}. Moreover, the unrestricted total count satisfies $A(X) \ll_{F,n,\varepsilon} X^{2+\varepsilon}$.
\end{theorem}

Third, in Section~\ref{sec:part3}, we establish a power-saving lower bound strictly above $X^{3/2}$ for the irreducible count $\Airr(X)$ with an exponent independent of the dimension $n$. This is the only step in the paper that uses Dedekind zeta zeros, and only for the cyclotomic extensions $F(\zeta_\ell)$ at large primes $\ell$.

\begin{theorem}[Lower bound for irreducibles]\label{thm:lower}
Fix a number field $F$ of degree $b = [F:\Q]$ and an integer $n \ge 1$, and set $\delta := \frac{1}{100b}$. Assume Input~B \textup{(}Section~\ref{sec:inputs}\textup{)} for the cyclotomic extensions $F(\zeta_\ell)$ at sufficiently large primes $\ell$. Then for every $0 < g < \delta$,
\begin{equation}\label{eq:lower-irr}
  \Airr(X) \gg_{F,n,g} X^{3/2+g}.
\end{equation}
\end{theorem}

Combining Theorems~\ref{thm:upper} and~\ref{thm:lower} immediately yields Theorem~\ref{thm:density} in Section~\ref{sec:densities}, where we also establish the distinct absolute Artin $L$-series bounds~\eqref{eq:density-L}.

\subsection{Key idea of the multi-field translated-box method and roadmap}\label{subsec:intro-idea}

A direct attempt to deduce Theorem~\ref{thm:fields} from the truncated Vojta inequality faces an immediate obstruction: applying the height inequality to a small algebraic integer in each field $E$ could land every point inside the unknown proper closed exceptional locus $Z$ of Input~A (Section~\ref{sec:inputs}). To defeat an arbitrary exceptional locus, we superpose the integer lattices of many competing fields $E$ at once. Using a shared Gaussian-period congruence at a single auxiliary prime $p$ chosen via a common disjoint cyclic field $K_{\mathrm{aux}}$, we carve out index-$p$ sublattices $\Lambda_E \subset j_E(\OO_E)$ that have no short vectors at the scale $R$ of our test box, yet whose dual lattices have no low-lying common frequencies or near-cancellations. Pairwise Fourier estimates via Poisson summation then produce a single translation vector $z$ (at a scale $H_{\mathrm{tr}}$ fixed \emph{before} the number of blocks $t$ is chosen) such that the translated box $z + R[0,1]^d$ meets the union $\bigcup_E \Lambda_E$ inside small balls around every node of a finite unisolvent interpolation grid. Taking a $t$-fold Cartesian power of these perturbed grid points yields a projective point $x \in \PP^{dt}$ guaranteed to escape $Z$.

Because truncation in Vojta's inequality charges each ramified prime of $Mp$ only once across all $t$ blocks, whereas the shared congruence at $p$ and tame-inertia discrete Fourier eigenvectors at $q \mid \Delta$ yield a linear-in-$t$ gain $t(\log p + \frac{1}{2}\log \Delta)$ against an archimedean cross-block difference cost controlled by $R$, choosing $t$ sufficiently large triggers a contradiction. At every finite and archimedean place we select only a \emph{linearly independent} subset of hyperplanes from our fixed arrangement, because a divisor comparison against all intersecting hyperplanes simultaneously is false.

In Section~\ref{sec:part2}, Jordan's theorem reduces any representation $\widetilde{V} = \Ind_F^\Q V$ (of dimension $m = nb$ and finite image $G$) to the bounded-degree Galois extension $K_{\mathrm{ab}}/\Q$ cut out by $G / N_{\mathrm{ab}}$ for a normal abelian subgroup $N_{\mathrm{ab}} \trianglelefteq G$ of index at most Jordan's bound $J_m$, controlled by Theorem~\ref{thm:fields}. Clifford theory then recovers each irreducible summand from the determinant character $\theta_i = \det W_i$ of an $N_{\mathrm{ab}}$-weight space $W_i$ up to bounded-order twists again controlled by Theorem~\ref{thm:fields}. At conductor primes $p \parallel q(\widetilde{V})$, self-duality restricts the local inertial determinant to order at most $2 \le J_m$, saving $\sqrt{p}$ at every singly-occurring prime and giving $O(X^{3/2+\varepsilon})$; conversely, any irreducible failing this exceptional condition possesses a witnessing reflection of order $h > J_m \ge 2$, which forces a unique transitive system of lines.

In Section~\ref{sec:part3}, we obtain a dimension-independent exponent $g < \frac{1}{100b}$ by reversing the natural order of choices: we first use Dedekind ERH on $F(\zeta_\ell)$ (via Greni\'e--Molteni~\cite{GM19}) together with a fully explicit Selberg upper-bound sieve to supply $\gg_F T/\log T$ degree-one primes of $F$ with $T^\theta$-smooth predecessors $p-1$, and only \emph{afterward} select an inducing cyclic extension $K/F$ of degree $n$ from a fixed finite list of quotients of a $C_n \times C_n$ compositum that splits a positive fraction of these primes completely. Cancelling the global unit obstruction on a tiny auxiliary set of primes yields $\gg_{F,n,g} X^{3/2+g}$ ray-class characters whose inductions to $F$ are irreducible.

The paper is organized as follows. Section~\ref{sec:inputs} records the two external preprint statements and standing notation. Sections~\ref{sec:part1}, \ref{sec:part2}, and~\ref{sec:part3} prove Theorems~\ref{thm:fields}, \ref{thm:upper}, and~\ref{thm:lower}, respectively. Section~\ref{sec:densities} deduces Theorem~\ref{thm:density} for both representations and distinct absolute Artin $L$-series, and Section~\ref{sec:discussion} discusses limitations and open directions.

\section{External Inputs and Standing Notation}\label{sec:inputs}

We record the two theorems from the recent unrefereed preprints~\cite{OAI-Vojta,OAI-ERH} used in Sections~\ref{sec:part1}--\ref{sec:densities}; all proofs in this paper establish deductions from these two statements.

\medskip
\noindent\textbf{Input A (Bounded-degree truncated Vojta inequality~\cite[Theorem~A, p.~2]{OAI-Vojta}; cf.~\cite{Voj87,Voj98}).}
Let $Y$ be a smooth, proper, and integral variety over a number field $k_0$, let $D$ be a reduced divisor on $Y$ with geometric normal crossings, let $\cA$ be a big line bundle on $Y$, let $B_{\deg} \ge 1$ be an integer, and let $\varepsilon_0 > 0$ be rational. Then there exists a proper closed subset $Z \subsetneq Y$ such that for all points $x \in (Y \setminus Z)(\Qbar)$ with $[k_0(x):k_0] \le B_{\deg}$,
\begin{equation}\label{eq:input-vojta}
  h(K_Y + D,\, x) \le \drd(k_0(x)) + N^{(1)}(D, x) + \varepsilon_0 h(\cA, x) + O(1),
\end{equation}
where $\drd(K) := [K:\Q]^{-1}\log|\disc(K/\Q)|$ denotes the logarithmic root discriminant \textup{(}denoted $d(K)$ in~\cite{OAI-Vojta}\textup{)}, and away from a fixed finite set of places, the level-$1$ truncated counting function $N^{(1)}(D, x)$ of~\cite[Theorem~A]{OAI-Vojta} counts each non-excluded finite place $w$ of $k_0(x)$ at which the integral reduction of $x$ meets $D$ at most once across the entire divisor $D$ \textup{(}even at crossings of distinct components of $D$\textup{)}, weighted by $[k_0(x):\Q]^{-1}\log\N(w)$.

\medskip
\noindent\textbf{Input B (Extended Riemann hypothesis for Dedekind zeta functions~\cite[Theorem~1.1, p.~1]{OAI-ERH}).}
For every number field $L$, every zero of the Dedekind zeta function $\zeta_L(s)$ in the open critical strip $0 < \RePart(s) < 1$ satisfies $\RePart(s) = \tfrac{1}{2}$.

\medskip
We use Input~A solely in Section~\ref{sec:part1} (with $Y$ a projective log resolution of a hyperplane arrangement and $\varepsilon_0 = 1$), and we use Input~B solely in Section~\ref{sec:part3} for the cyclotomic extensions $L_\ell = F(\zeta_\ell)$ at sufficiently large primes $\ell$. Neither general Artin holomorphy nor any explicit constant from~\cite{Alp26} is assumed.

\medskip
\noindent\textbf{Standing notation.}
Throughout, $F$ is a fixed number field of degree $b = [F:\Q]$ and absolute discriminant $\Delta_F = |\disc(F/\Q)|$, and $n \ge 1$ is reserved exclusively for the dimension of Artin representations. In Section~\ref{sec:part1}, the field degree is denoted $d_0$ (and $d \ge 2$ after reducing to Galois closures) so that it never collides with $n$. For a positive integer $N$, $\omega(N)$ denotes the number of distinct prime divisors of $N$ and $\varphi(N)$ denotes Euler's totient function. We write $f \ll g$ or $f = O(g)$ to mean $|f| \le C g$ for an implied constant $C > 0$ depending only on the subscripted parameters (and $f \asymp g$ for $f \ll g \ll f$). The symbol $L(s, V)$ is reserved for Artin $L$-series.

\section{Fixed-Ramification Field Counting from Truncated Vojta}\label{sec:part1}

In this section we prove Theorem~\ref{thm:fields} and Corollary~\ref{cor:field-conseq} from Input~A alone.

\subsection{Reduction to Galois fields, common discriminant, and auxiliary cyclic field}\label{subsec:p1-params}

When $d_0 = 1$, $\Q$ is the unique subfield of degree~$1$, so Theorem~\ref{thm:fields} holds trivially. Assume $d_0 \ge 2$. Passing from a degree-$d_0$ subfield of $\Qbar$ to its normal closure over $\Q$ produces a Galois extension of degree dividing $d_0!$, introduces no new ramified rational primes, and contains at most $O_{d_0}(1)$ subfields. It therefore suffices to prove Theorem~\ref{thm:fields} for Galois extensions $E/\Q$ of a fixed degree $d \ge 2$.

For any fixed positive integer $M$, local different exponents in degree $d$ are bounded at every prime divisor of $M$, so the absolute discriminants $|\disc(E/\Q)|$ of degree-$d$ extensions unramified outside $M$ are bounded; by the Hermite--Minkowski theorem, only finitely many such fields exist for each fixed $M$. Consequently, if the bound $O_{d,\varepsilon}(M^\varepsilon)$ failed, there would exist a real number $0 < \eta < 1$ and an unbounded sequence of positive integers $M$ each admitting at least $M^\eta$ distinct Galois extensions $E/\Q$ of degree $d$ unramified outside the prime divisors of $M$.

For every prime $q \mid M$ with $q > d$, ramification in $E$ is tame and $\ord_q|\disc(E/\Q)| \le d - 1$; at primes $q \le d$, bounded-degree local extensions have bounded different exponent. Hence there is a constant $C_0 = C_0(d) \ge 1$ such that $|\disc(E/\Q)| \le M^{C_0}$ for every such $E$, and the number of possible values of $|\disc(E/\Q)|$ is at most $O_d(1)^{\omega(M)} = M^{o(1)}$. By the pigeonhole principle, passing to a subfamily of size at least $M^{3\eta/4}$ (for large $M$), we may assume all retained fields $E$ share the same absolute discriminant $\Delta = |\disc(E/\Q)|$ and the same signature $(r_1, r_2)$ with $r_1 + 2r_2 = d$.

Choose $d$ distinct rational primes $\ell_1, \dots, \ell_d \equiv 1 \pmod d$, and let $K_j \subset \Q(\zeta_{\ell_j})$ be the unique cyclic subfield of degree $d$. Because the $\ell_j$ are distinct primes, the fields $K_1, \dots, K_d$ are jointly linearly disjoint over $\Q$. If a degree-$d$ Galois field $E$ met every $K_j$ nontrivially, then the nontrivial intersections $E \cap K_j$ would remain jointly linearly disjoint inside $E$, forcing $[E:\Q] \ge 2^d > d$, a contradiction. Thus each $E$ satisfies $E \cap K_j = \Q$ (hence is linearly disjoint from $K_j$, as both are Galois) for at least one $j$. Passing to a further subfamily and a subsequence of unbounded $M$, we fix one signature $(r_1, r_2)$ and one auxiliary cyclic field $K_{\mathrm{aux}} = K_j$ of degree $d$ and prime conductor $\ell_0 = \ell_j$ linearly disjoint from every retained $E$, while preserving at least $M^{\eta/2}$ distinct fields $E$ for each $M$ in the sequence. (We do \emph{not} require the compositum of distinct varying fields $E$ to be disjoint from $K_{\mathrm{aux}}$.)

Now fix positive real exponents $\beta$ and $\alpha_0$ satisfying
\[
  0 < d\beta < \frac{\eta}{6}, \qquad \alpha_0 > 1, \qquad \frac{\alpha_0}{d} - \beta > C_0 + 2,
\]
and define the scales
\begin{equation}\label{eq:p1-scales}
\begin{aligned}
  P &:= M^{\alpha_0}, & R &:= (P\sqrt{\Delta})^{1/d} M^{-\beta}, & \kappa_0 &:= \alpha_0 + C_0 + 1, \\
  \gamma_0 &:= d^2 \kappa_0 + 1, & \gamma_1 &:= \gamma_0 + 4, & H_{\mathrm{tr}} &:= M^{\gamma_1}.
\end{aligned}
\end{equation}
Since $1 \le \Delta \le M^{C_0}$, for large $M$ we have $M^{C_0 + 2} \le R \le H_{\mathrm{tr}}$, $R / \Delta \ge M^2$, and $p\Delta \le 2P\Delta \le M^{\kappa_0}$ whenever $p \in [P, 2P]$. Note that all exponents in~\eqref{eq:p1-scales} are fixed \emph{before} choosing the number of blocks $t$ in Section~\ref{subsec:p1-vojta}. All implied constants below may depend on $d, \eta, K_{\mathrm{aux}}, \alpha_0, \beta$, but never on $M$ or the varying fields $E$.

\subsection{A shared Gaussian-period congruence and prime selection}\label{subsec:p1-cong}

Let $\tau$ generate $\Gal(K_{\mathrm{aux}}/\Q)$. For each divisor $f \mid d$, let $K_{\mathrm{aux}, f}$ denote the unique degree-$f$ subfield of $K_{\mathrm{aux}}$, and set $c_1 := 1$ for $f = 1$, while for $f > 1$ define the Gaussian period
\[
  c_f := \sum_{a \in H_f} \zeta_{\ell_0}^a \in \OO_{K_{\mathrm{aux}, f}},
\]
where $H_f \le (\Z/\ell_0\Z)^\times$ is the unique subgroup of index $f$. Because the $\ell_0 - 1$ nontrivial $\ell_0$-th roots of unity form a $\Q$-basis of $\Q(\zeta_{\ell_0})$ and the cosets of $H_f$ are disjoint, the conjugates $\tau^i(c_f)$ ($0 \le i < f$) are linearly independent over $\Q$, hence over each retained field $E$ by linear disjointness of $E$ and $K_{\mathrm{aux}}$. By the prime number theorem in arithmetic progressions, there are $\gg P / \log P$ rational primes $p \in [P, 2P]$ with $\Frob_p(K_{\mathrm{aux}}/\Q) = \tau$. Excluding finitely many primes (independent of $M$), the reductions $\overline{\tau^i(c_f)}$ modulo any prime above $p$ are distinct and nonzero for every $f \mid d$; in particular, the residue class $\overline{c_f}$ has exact degree $f$ over $\F_p$.

Fix once and for all a coordinate convention for the Minkowski embedding $j_E : E \hookrightarrow \R^d$, listing the $r_1$ real embeddings followed by the pairs $(\RePart \sigma', \ImPart \sigma')$ at one embedding from each of the $r_2$ complex conjugate pairs. For large $M$, every $p \in [P, 2P]$ satisfies $p > \max(M, \ell_0)$ and is unramified in $E K_{\mathrm{aux}}$. For each retained $E$ and each admissible $p \in [P, 2P]$, choose a prime $\mathfrak{P}$ of $E K_{\mathrm{aux}}$ above $p$, let $\fp = \mathfrak{P} \cap E$, and let $\sigma \in \Gal(E/\Q)$ be the Frobenius of $\mathfrak{P}$ on $E$, of order $f \mid d$. Define the sublattice $\Lambda_E \subset j_E(\OO_E)$ as the image of those $x \in \OO_E$ satisfying the congruence
\begin{equation}\label{eq:p1-congruence}
  \sum_{i=0}^{f-1} \tau^i(c_f)\,\sigma^i(x) \equiv 0 \pmod{\mathfrak{P}}.
\end{equation}

\begin{lemma}[Covolume and prime selection]\label{lem:p1-prime}
For each retained $E$ and admissible $p \in [P,2P]$, the sublattice $\Lambda_E \subset j_E(\OO_E)$ has index $p$ and covolume $V_\Lambda = 2^{-r_2} p \sqrt{\Delta}$. Moreover, for sufficiently large $M$, there exists a single admissible prime $p \in [P,2P]$ and a subfamily of $N_{\mathrm{fld}} \ge M^{\eta/3}$ fields $E$ for which $\Lambda_E$ contains no nonzero vector of Euclidean length at most $R$. In particular, every translate of a box of side length $O(R)$ contains at most $O_d(1)$ points of each retained $\Lambda_E$.
\end{lemma}

\begin{proof}
Inside the residue field of $\mathfrak{P}$ over $\F_p$, the unique subfield of order $p^f$ coincides with both the residue field of $K_{\mathrm{aux}, f}$ and the residue field of $E$ at $\fp$. Modulo $\mathfrak{P}$, the left-hand side of~\eqref{eq:p1-congruence} reduces to $\Tr_{\F_{p^f}/\F_p}(\overline{c_f}\,\overline{x})$. Since $\overline{c_f} \neq 0$ and the finite-field trace pairing is nondegenerate, \eqref{eq:p1-congruence} cuts out an $\F_p$-hyperplane in $\OO_E/\fp$, hence an index-$p$ sublattice $\Lambda_E \subset j_E(\OO_E)$ of covolume $p\,\mathrm{covol}(j_E(\OO_E)) = 2^{-r_2} p\sqrt{\Delta}$.

Fix $E$ and discard every admissible $p \in [P,2P]$ for which $\Lambda_E$ has a nonzero vector of length at most $R$. Every nonzero $x \in \OO_E$ satisfies $\|j_E(x)\| \gg_d |\N_{E/\Q}(x)|^{1/d} \ge 1$. By Minkowski's second theorem, $j_E(\OO_E)$ contains $d$ linearly independent vectors of lengths $O_d(\sqrt{\Delta})$, spanning a sublattice whose fundamental parallelepiped has diameter $O_d(\sqrt{\Delta})$. Counting points in each coset by translation and noting that $R \gg \sqrt{\Delta}$ yields $O_d(R^d/\sqrt{\Delta})$ nonzero $x \in \OO_E$ with $\|j_E(x)\| \le R$. For each such $x$ and each of the at most $d$ choices of $\sigma \in \Gal(E/\Q)$, the algebraic integer $\alpha_{x,\sigma} := \sum_{i=0}^{f-1} \tau^i(c_f)\sigma^i(x)$ is nonzero by $E$-linear independence of $\{\tau^i(c_f)\}_{i=0}^{f-1}$. Its degree over $\Q$ is at most $d^2$, and all its conjugates have modulus $O_d(R)$ (since $|c_f| \le \ell_0 = O_d(1)$, with $\ell_0$ chosen from $d$ primes depending only on $d$), so $|\N(\alpha_{x,\sigma})| \ll R^{d^2} \le M^{O_{d,\alpha_0,C_0}(1)}$. Hence $\N(\alpha_{x,\sigma})$ has at most $O_{d,\alpha_0,C_0}(1)$ prime divisors $p \ge P$. Multiplying by the number of $(x,\sigma)$ shows that at most
\[
  O_{d,\alpha_0,C_0}\!\left(\frac{R^d}{\sqrt{\Delta}}\right) = O_{d,\alpha_0,C_0}\bigl(P M^{-d\beta}\bigr)
\]
admissible primes $p \in [P,2P]$ are discarded for each fixed $E$. Since there are $\gg P / \log P$ admissible primes in $[P,2P]$ and at least $M^{\eta/2}$ fields $E$, averaging over $p$ produces a single prime $p \in [P,2P]$ good for at least $N_{\mathrm{fld}} \ge M^{\eta/3}$ fields $E$ when $M$ is large. The final packing statement follows immediately from the minimum distance $> R$ in $\Lambda_E$.
\end{proof}

Fix such a prime $p \in [P,2P]$ and the resulting family of $N_{\mathrm{fld}} \ge M^{\eta/3}$ fields $E$ and sublattices $\Lambda_E$.

\subsection{Dual lattices and exclusion of common frequencies}\label{subsec:p1-duals}

For any $y \in E$, define $j_E^\#(y) \in \R^d$ by taking the real embeddings of $y$ together with the pairs $(2\RePart \sigma'(y),\, -2\ImPart \sigma'(y))$ at the chosen complex embeddings $\sigma'$. Then the standard Euclidean inner product satisfies $j_E(x) \cdot j_E^\#(y) = \Tr_{E/\Q}(xy)$, so by nondegeneracy of the rational trace pairing every vector of the Euclidean dual lattice $\Lambda_E^*$ has the form $j_E^\#(y)$ for a unique $y \in E$. Since $p\,j_E(\OO_E) \subset \Lambda_E$, every $j_E^\#(y) \in \Lambda_E^*$ satisfies $p y \in \mathfrak{D}_{E/\Q}^{-1}$ (the inverse different of $E/\Q$); since $[\mathfrak{D}_{E/\Q}^{-1} : \OO_E] = \Delta$, it follows that $p\Delta y \in \OO_E$.

\begin{lemma}[Common and pairwise dual frequencies]\label{lem:p1-dual}
Let $E, E'$ be distinct fields in the retained family.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Every nonzero vector $\xi \in \Lambda_E^* \cap \Lambda_{E'}^*$ satisfies $|\xi| \gg_d \Delta^{-1}$.
  \item For any $\xi \in \Lambda_E^*$ and $\xi' \in \Lambda_{E'}^*$ with $|\xi|, |\xi'| \le 1$ and $\xi + \xi' \neq 0$, one has
  \begin{equation}\label{eq:p1-dual-sep}
    |\xi + \xi'| \gg_d (p\Delta)^{-d^2} \ge c_d M^{-d^2\kappa_0},
  \end{equation}
  and the same lower bound holds for any single nonzero $\xi \in \Lambda_E^*$ with $|\xi| \le 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write $\xi = j_E^\#(y) = j_{E'}^\#(y')$ with $y \in E \setminus \{0\}$ and $y' \in E' \setminus \{0\}$. Equating the first real Minkowski coordinate (if $r_1 > 0$) or the first complex coordinate pair $(2\RePart \sigma_1,\, -2\ImPart \sigma_1)$ (if $r_1 = 0$) yields $\sigma_1(y) = \sigma_1'(y')$ for fixed embeddings $\sigma_1 : E \hookrightarrow \C$ and $\sigma_1' : E' \hookrightarrow \C$. Since $E$ and $E'$ are Galois over $\Q$, their intersection $E_0 := E \cap E'$ is also Galois over $\Q$, and $\sigma_1(y) \in \sigma_1(E) \cap \sigma_1'(E') = E_0$; hence $y \in E_0 \subsetneq E$.

We claim that $y$ is integral at every prime of $E$ above $p$. Localize at $p$ before reducing $py$ modulo $p$ (so denominators away from $p$ do not interfere). Because $p$ is unramified in $E$, the trace pairing on $\OO_E/p\OO_E \cong \prod_{\fq \mid p} \OO_E/\fq$ is nondegenerate, and $\overline{py}$ annihilates the kernel of the congruence~\eqref{eq:p1-congruence}. By~\eqref{eq:p1-congruence}, that annihilator is the one-dimensional $\F_p$-span of the tuple supported solely at the single prime $\fp$ with entry $\overline{c_f} \in \OO_E/\fp$. If the reduction $\overline{py}$ were nonzero, then because $py \in E_0$, it would have to be nonzero at every prime of $E$ lying over $\fp_0 := \fp \cap E_0$. Hence $\fp$ would be the unique prime of $E$ over $\fp_0$. Since $p$ is unramified, the residue degree of $\fp$ over $\fp_0$ would equal $[E:E_0] > 1$, so the residue field $\OO_{E_0}/\fp_0$ would be a proper subfield of $\OO_E/\fp \cong \F_{p^f}$. Yet the entry of $\overline{py}$ at $\fp$ lies in $\OO_{E_0}/\fp_0$ while being a nonzero $\F_p$-multiple of $\overline{c_f}$, which has full degree $f$ over $\F_p$---a contradiction. Thus $py \equiv 0 \pmod{p\OO_{E,(p)}}$, meaning $y$ is integral above $p$. Combining with $p\Delta y \in \OO_E$ gives $\Delta y \in \OO_E \setminus \{0\}$, whose norm bound forces $|\xi| \gg_d \Delta^{-1}$.

(ii) Write $\xi = j_E^\#(y)$ and $\xi' = j_{E'}^\#(y')$. Since $\xi + \xi' \neq 0$, at some matched real embedding or complex embedding pair the complex sum $z_0 := \sigma_1(y) + \sigma_2(y')$ is a nonzero element of the compositum $EE'$ (which has degree at most $d^2$ over $\Q$), and satisfies $|\xi + \xi'| \ge |z_0|$ (since at any complex pair the Euclidean norm of $(2\RePart z_0,\, -2\ImPart z_0)$ equals $2|z_0|$). All conjugates of $z_0$ have modulus $O_d(1)$, and multiplying by $p\Delta$ produces a nonzero algebraic integer in $EE'$. Taking the norm from $EE'$ to $\Q$ gives $|z_0| \gg_d (p\Delta)^{-d^2}$, proving~\eqref{eq:p1-dual-sep} since $p\Delta \le M^{\kappa_0}$. Setting $\xi' = 0$ covers a single nonzero frequency. Note that only two fields enter this estimate, independently of the block count $t$ chosen later.
\end{proof}

\subsection{Hitting a finite collection of balls in one translated box}\label{subsec:p1-box}

\begin{proposition}[Translated-box hitting]\label{prop:p1-box}
Let $\mathcal{B}_1, \dots, \mathcal{B}_k \subset (0,1)^d$ be any fixed finite collection of nonempty open balls. Then for all sufficiently large $M$ in the sequence, there exists $z \in \R^d$ with $|z| \le H_{\mathrm{tr}}$ such that for every $1 \le j \le k$,
\[
  (z + R\mathcal{B}_j) \cap \bigcup_{E} \Lambda_E \neq \emptyset,
\]
where the union runs over the $N_{\mathrm{fld}}$ retained lattices.
\end{proposition}

\begin{proof}
Fix a single ball $\mathcal{B}_j$, choose a nonzero smooth function $u \ge 0$ supported in $\mathcal{B}_j$, and choose a smooth probability density $\psi_0$ supported in the unit ball of $\R^d$. Sample $z \in \R^d$ with probability density $H_{\mathrm{tr}}^{-d}\psi_0(z/H_{\mathrm{tr}})$ (so $|z| \le H_{\mathrm{tr}}$ almost surely), and define
\[
  F_E(z) := \sum_{x \in \Lambda_E} u\!\left(\frac{x - z}{R}\right), \qquad \mu := \frac{R^d}{V_\Lambda} \asymp M^{-d\beta}.
\]
Using the Fourier transform $\widehat{f}(\xi) := \int_{\R^d} f(w) e^{-2\pi i w\cdot \xi}\,dw$, Poisson summation yields
\begin{equation}\label{eq:p1-poisson}
  F_E(z) = \mu \sum_{\xi \in \Lambda_E^*} \widehat{u}(R\xi)\, e^{-2\pi i z\cdot \xi}.
\end{equation}
Integrating~\eqref{eq:p1-poisson} against the law of $z$ multiplies the $\xi$-term by $\widehat{\psi_0}(H_{\mathrm{tr}}\xi)$, and for distinct $E, E'$ integrating $F_E(z)F_{E'}(z)$ multiplies the $(\xi, \xi')$-term by $\widehat{\psi_0}(H_{\mathrm{tr}}(\xi+\xi'))$.

To bound the nonconstant terms, observe that multiplication by $p\Delta$ maps $\Lambda_E^*$ into $j_E^\#(\OO_E)$, in which distinct points are separated by a positive constant depending only on $d$. Volume packing therefore gives at most $O_d((1 + p\Delta T')^d)$ vectors $\xi \in \Lambda_E^*$ with $|\xi| \le T'$. Fix any rapid-decay exponent $D_{\mathrm{dec}} > 4d\kappa_0 + 30$, so that $|\widehat{u}(w)|, |\widehat{\psi_0}(w)| \ll_{u,\psi_0,D_{\mathrm{dec}}} (1+|w|)^{-D_{\mathrm{dec}}}$. Splitting the double sum for $\mathbb{E}[F_E(z)F_{E'}(z)] - (\mu\int u)^2$ into three regimes (and handling the single sum for $\mathbb{E}[F_E(z)] - \mu\int u$ identically) gives, by Lemma~\ref{lem:p1-dual},
\begin{align*}
  \max(|\xi|, |\xi'|) > 1 &\colon\; O\bigl(M^{2d\kappa_0} R^{-D_{\mathrm{dec}}}\bigr) && \text{(by dyadic summation)},\\
  |\xi|,|\xi'| \le 1,\; \xi + \xi' \neq 0 &\colon\; O\bigl(M^{2d\kappa_0 - 4D_{\mathrm{dec}}}\bigr) && \text{(since $H_{\mathrm{tr}}|\xi+\xi'| \gg_d M^5 \ge M^4$)},\\
  0 < |\xi| \le 1,\; \xi' = -\xi &\colon\; O\bigl(M^{2d\kappa_0 - 2D_{\mathrm{dec}}}\bigr) && \text{(since $R|\xi| \gg_d R/\Delta \ge M^2$)}.
\end{align*}
Because $R \ge M^{C_0+2} \ge M^2$ and $D_{\mathrm{dec}} > 4d\kappa_0 + 30$, all three error terms are $O(M^{-10})$ (with constants depending on $u, \psi_0$, affecting no exponent). Thus
\[
  \mathbb{E}[F_E(z)] = \mu\!\int u + O(M^{-10}), \qquad
  \mathbb{E}[F_E(z)F_{E'}(z)] = \Bigl(\mu\!\int u\Bigr)^2 + O(M^{-10}) \quad (E \neq E').
\]
On the diagonal $E = E'$, Lemma~\ref{lem:p1-prime} bounds $F_E(z) \ll_{d,u} 1$, so $\mathbb{E}[F_E(z)^2] \ll_{d,u} \mathbb{E}[F_E(z)] \ll \mu$. Summing over all $N_{\mathrm{fld}}$ retained fields, the total $F_{\mathrm{tot}}(z) := \sum_E F_E(z)$ has mean $\mathbb{E}[F_{\mathrm{tot}}(z)] \asymp N_{\mathrm{fld}}\mu$ and variance
\[
  \mathrm{Var}\bigl(F_{\mathrm{tot}}(z)\bigr) \ll N_{\mathrm{fld}}\mu + N_{\mathrm{fld}}^2 M^{-10}.
\]
Since $N_{\mathrm{fld}}\mu \gg M^{\eta/3 - d\beta} \to \infty$ (as $d\beta < \eta/6$) and $M^{-10}/\mu^2 \ll M^{2d\beta - 10} \to 0$, Chebyshev's inequality implies $\mathbb{P}(F_{\mathrm{tot}}(z) = 0) \to 0$ as $M \to \infty$. A union bound over the fixed finite list $j = 1, \dots, k$ gives a vector $z$ with $|z| \le H_{\mathrm{tr}}$ hitting every $z + R\mathcal{B}_j$.
\end{proof}

\subsection{The hyperplane arrangement and local comparison lemma}\label{subsec:p1-vojta}

Fix a positive integer $t$ large enough that
\begin{equation}\label{eq:p1-t}
  t d \beta > (d + 1)\gamma_1 + 2 + \alpha_0,
\end{equation}
and set $r := dt$. In projective space $\PP^r$ with homogeneous coordinates $(X_0 : X_{1,1} : \dots : X_{1,d} : \dots : X_{t,1} : \dots : X_{t,d})$---a leading coordinate $X_0$ followed by $t$ blocks of $d$ coordinates---work over the fixed Galois ground field
\[
  k_0 := K_{\mathrm{aux}}\bigl(\zeta_{\lcm(1,\dots,d)}\bigr).
\]
Consider the finite arrangement $\cH$ of hyperplanes in $\PP^r_{k_0}$, closed under within-block coordinate permutations and Galois conjugation of coefficients, consisting of:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item the coordinate hyperplanes $X_0 = 0$ and $X_{j,a} = 0$ ($1 \le j \le t$, $1 \le a \le d$);
  \item all pairwise equalities $X_0 = X_{j,a}$ and $X_{j,a} = X_{j',a'}$ for distinct coordinates;
  \item within each block $j$, for every divisor $f \mid d$ and every ordered $f$-tuple $(a_0, \dots, a_{f-1})$ of distinct indices in $\{1, \dots, d\}$, the linear form $\sum_{i=0}^{f-1} \tau^i(c_f)\, X_{j,a_i} = 0$ of~\eqref{eq:p1-congruence} and all its conjugates over $\Q$;
  \item within each block $j$, for every $1 \le a \le d$ and every ordered $a$-tuple $(i_0, \dots, i_{a-1})$ of distinct indices in $\{1, \dots, d\}$, every row $\sum_{s=0}^{a-1} \zeta_a^{\nu s}\, X_{j,i_s} = 0$ ($0 \le \nu < a$) of the $a \times a$ discrete Fourier matrix.
\end{enumerate}

Let $\pi : Y \to \PP^r_{k_0}$ be a projective log resolution of the arrangement $\cH$ that is an isomorphism outside $\cH$, and let $D := (\pi^{-1}\cH)_{\mathrm{red}}$ be the reduced total boundary divisor, which has geometric normal crossings. Set
\[
  \cE_0 := K_Y + D - \pi^* K_{\PP^r},
\]
with compatible canonical representatives. Since $\pi$ is birational between smooth projective varieties and isomorphic off $\cH$, the relative canonical divisor $K_Y - \pi^* K_{\PP^r}$ is effective and supported on $D$, whence $\cE_0 \ge D$.

\begin{lemma}[Local comparison lemma]\label{lem:p1-local-comp}
Let $\{H_1, \dots, H_s\} \subset \cH$ be any subset of hyperplanes whose defining linear forms are linearly independent \textup{(}so $1 \le s \le r+1$\textup{)}. Then as divisors on $Y$,
\begin{equation}\label{eq:p1-div-ineq}
  \cE_0 \ge \pi^*\!\left(\sum_{i=1}^s H_i\right).
\end{equation}
\end{lemma}

\begin{proof}
Because the defining linear forms of $H_1, \dots, H_s$ are linearly independent, the union $\bigcup_{i=1}^s H_i$ has simple normal crossings on $\PP^r$. Equivalently,~\eqref{eq:p1-div-ineq} asserts that the pullback of the logarithmic canonical sheaf $\OO_{\PP^r}(K_{\PP^r} + \sum_{i=1}^s H_i)$ embeds into $\OO_Y(K_Y + D)$. Around any point of $\PP^r$, pick local analytic or \'etale coordinates $u_1, \dots, u_r$ in which the hyperplanes among $H_1, \dots, H_s$ passing through the point are $u_1 = 0, \dots, u_j = 0$ ($0 \le j \le \min(s, r)$). A local generator of $\OO_{\PP^r}(K_{\PP^r} + \sum_{i=1}^s H_i)$ is
\[
  \frac{du_1}{u_1} \wedge \cdots \wedge \frac{du_j}{u_j} \wedge du_{j+1} \wedge \cdots \wedge du_r.
\]
Near any point of $Y$ lying over this point, each pullback $\pi^* u_i$ ($1 \le i \le j$) vanishes along $\pi^{-1}(H_i) \subset D$ and therefore takes the form of a unit times a monomial in local defining equations of the normal crossings divisor $D$. Taking logarithmic differentials shows that $\pi^*(du_i/u_i)$ has at worst simple logarithmic poles along $D$, while $\pi^*(du_i)$ is regular for $i > j$. Hence the pulled-back generator is a local section of $\OO_Y(K_Y + D)$, proving~\eqref{eq:p1-div-ineq} for every $s \le r+1$.
\end{proof}

\begin{remark}\label{rem:p1-indep-needed}
The linear independence hypothesis in Lemma~\ref{lem:p1-local-comp} is essential: if three concurrent lines in $\PP^2$ are blown up at their common intersection point, the relative canonical divisor contributes coefficient $1$ to the exceptional divisor $E_{\mathrm{exc}}$ and $D$ contributes $1$, whereas the pullback of the three lines contributes $3$, yielding coefficient $-1$ on $E_{\mathrm{exc}}$. We therefore select only linearly independent subsets of $\cH$ at each place in Section~\ref{subsec:p1-gains}.
\end{remark}

For a point $x \in (\PP^r \setminus \cH)(K_{\mathrm{pt}})$ over a finite extension $K_{\mathrm{pt}} \supset k_0$ and a place $w$ of $K_{\mathrm{pt}}$ above a rational place $v$, normalize the local hyperplane height of a linear form $\phi$ by
\[
  h_w(x; \phi) := \frac{[K_{\mathrm{pt}, w} : \Q_v]}{[K_{\mathrm{pt}} : \Q]} \log\frac{\|x\|_w}{|\phi(x)|_w},
\]
where $\|x\|_w$ is the $w$-adic sup norm of the homogeneous coordinates and $|\cdot|_w$ extends the standard absolute value on $\Q_v$. Because $\cH$ is finite, extending the finitely many effective divisor inequalities $\cE_0 \ge D$ and~\eqref{eq:p1-div-ineq} to integral models outside a fixed finite set of places $S_{\mathrm{mod}}$ (and using boundedness of section norms on the projective variety $Y$ at the remaining places) yields a local height decomposition $h(\cE_0, \tilde{x}) = \sum_w h_w(\cE_0, \tilde{x})$ (where $\tilde{x} = \pi^{-1}(x)$) such that:
\begin{itemize}
  \item at every place $w$ of $K_{\mathrm{pt}}$, $h_w(\cE_0, \tilde{x}) \ge \sum_{i=1}^s h_w(x; \phi_i) - \frac{[K_{\mathrm{pt},w}:\Q_v]}{[K_{\mathrm{pt}}:\Q]}\, O(1)$ simultaneously for every linearly independent subset $\{\phi_1, \dots, \phi_s\}$ of forms in $\cH$, with the $O(1)$ error vanishing outside $S_{\mathrm{mod}}$;
  \item at every finite place $w$ outside $S_{\mathrm{mod}}$, $h_w(\cE_0, \tilde{x}) \ge N_w^{(1)}(D, \tilde{x})$ (since $\cE_0 \ge D \ge 0$, covering both contact and non-contact places).
\end{itemize}

Apply Input~A~\eqref{eq:input-vojta} to $(Y, D)$ over $k_0$ with big line bundle $\cA = \pi^*\OO_{\PP^r}(1)$, tolerance $\varepsilon_0 = 1$, and degree bound $B_{\deg} = d^t$. Since $\pi^* K_{\PP^r} = -(r+1)\pi^*\OO_{\PP^r}(1)$, there is a proper closed subset $Z \subsetneq \PP^r_{k_0}$ containing $\cH$ such that every $x \in (\PP^r \setminus Z)(\Qbar)$ with $[k_0(x):k_0] \le d^t$ satisfies
\begin{equation}\label{eq:p1-main-height}
  h(\cE_0, \tilde{x}) - N^{(1)}(D, \tilde{x}) \le (r + 2) h(x) + \drd(k_0(x)) + O(1),
\end{equation}
where $h(x)$ is the standard logarithmic Weil height on $\PP^r$.

\subsection{Escaping the excluded locus via a perturbed interpolation grid}\label{subsec:p1-escape}

Set $X_0 = 1$ on the standard affine chart $\mathbb{A}^r \subset \PP^r$, and enclose $Z \cap \mathbb{A}^r$ in the zero set of a single nonzero polynomial $Q \in k_0[u_1, \dots, u_r]$ of degree at most $m_{\mathrm{deg}}$ (fixed once $Z$ is fixed). The fixed embedding ordering of Section~\ref{subsec:p1-cong} determines a single invertible $\C$-linear map $\Psi : \C^d \to \C^d$ sending the complexified Minkowski coordinates of any $E$ (with the fixed signature $(r_1, r_2)$) to its $d$ Galois conjugates.

Inside the open unit cube $(0,1)^d$, form the $d$-fold product grid $\mathcal{G} = \{g_0, \dots, g_{m_{\mathrm{deg}}}\}^d$ using $m_{\mathrm{deg}} + 1$ distinct points in $(0,1)$ per axis. By univariate Lagrange interpolation iterated coordinate by coordinate, evaluation on the $t$-fold Cartesian power $\mathcal{G}^t \subset (0,1)^r$ is injective on the space of complex polynomials in $r$ variables of degree at most $m_{\mathrm{deg}}$. Hence some square evaluation minor of a basis of this polynomial space on $\mathcal{G}^t$ is nonzero. By continuity, there is a sufficiently small radius $\rho_0 > 0$ (depending only on $m_{\mathrm{deg}}, d, t$, independent of $M$ and $z$) such that \emph{any} choice of one perturbed point inside each open ball $\mathcal{B}_w = B(w, \rho_0) \subset (0,1)^d$ ($w \in \mathcal{G}$) produces a $t$-fold Cartesian power on which that minor remains nonzero. Because simultaneous translation by $z$, nonzero dilation by $R$ in every block, and the blockwise invertible linear map $\Psi^{\oplus t}$ act by degree-preserving automorphisms on the space of polynomials of degree $\le m_{\mathrm{deg}}$, the same nonvanishing holds after applying $w \mapsto \Psi(z + R w)$ to every block (Figure~\ref{fig:p1-box}).

Apply Proposition~\ref{prop:p1-box} to the finite collection of balls $\{B(w, \rho_0) : w \in \mathcal{G}\}$ in $(0,1)^d$. For all sufficiently large $M$, we obtain a translation $z$ with $|z| \le H_{\mathrm{tr}}$ and, for each $w \in \mathcal{G}$, a lattice point $j_{E_w}(\alpha_w) \in \Lambda_{E_w} \cap (z + R B(w, \rho_0))$ for some retained field $E_w$. Taking the $t$-fold Cartesian power of the resulting conjugate vectors yields a tuple $(\alpha_1, \dots, \alpha_t)$ (possibly with repeated fields $E_j$, which causes no issue) whose projective point
\[
  x = \bigl(1 : \sigma_{1,1}(\alpha_1) : \dots : \sigma_{1,d}(\alpha_1) : \dots : \sigma_{t,1}(\alpha_t) : \dots : \sigma_{t,d}(\alpha_t)\bigr) \in \PP^r(\Qbar)
\]
lies outside $Z$ (and in particular outside $\cH$).

Because $x \notin \cH$, the coordinates within each block $j$ are pairwise distinct, so $\alpha_j$ is a primitive element of $E_j$. Since $X_0 = 1$, the coordinate field $k_0(x)$ generated over $k_0$ by all affine coordinates of $x$ is \emph{literally} the Galois compositum
\[
  K_{\mathrm{pt}} := k_0(x) = k_0 E_1 \cdots E_t,
\]
which satisfies $[K_{\mathrm{pt}} : k_0] \le d^t$. Thus $\drd(k_0(x))$ and $N^{(1)}(D, \tilde{x})$ in~\eqref{eq:p1-main-height} are taken over $K_{\mathrm{pt}}$ itself. Outside a fixed finite set of primes (dividing $\disc(k_0/\Q)$ or $\le d^t$), $K_{\mathrm{pt}}$ is tamely ramified and unramified outside the prime divisors of $M$; each prime $q \mid M$ has ramification index $e_q \ge 1$ contributing at most $(1 - 1/e_q)\log q \le \log q$ to $\drd(K_{\mathrm{pt}})$ (since $\sum_{w \mid q} e_w f_w = [K_{\mathrm{pt}}:\Q]$), while the finitely many small primes contribute $O(1)$ for the fixed degree bound $[K_{\mathrm{pt}}:\Q] \le [k_0:\Q]d^t$. Therefore
\begin{equation}\label{eq:p1-drd}
  \drd(K_{\mathrm{pt}}) \le \log M + O(1),
\end{equation}
with coefficient $1$ independent of $t$. Moreover, every coordinate of $x$ is an algebraic integer of archimedean size $O_d(H_{\mathrm{tr}} + R) = O_d(H_{\mathrm{tr}})$, so $\|x\|_w = 1$ at every finite place $w$ and
\begin{equation}\label{eq:p1-hx}
  h(x) \le \log H_{\mathrm{tr}} + O(1) = \gamma_1 \log M + O(1).
\end{equation}

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[>=Latex, font=\footnotesize]
  \begin{scope}
    \node[font=\small\bfseries, anchor=south] at (2.8, 5.18) {(a) Superposed lattices in $z + R[0,1]^d$};
    \draw[thick, fill=green!5!white] (0.4, 0.4) rectangle (5.2, 4.60);
    \node[anchor=south west, font=\scriptsize, text=black!78] at (0.38, 4.65) {$z + R[0,1]^d$ \textup{($|z| \le H_{\mathrm{tr}}$)}};

    \fill[red!18!white, draw=red!65!black, line width=0.8pt]
      (0.4, 1.80) .. controls (1.95, 1.85) and (2.95, 2.85) .. (3.85, 4.60)
      -- (4.35, 4.60) .. controls (3.45, 2.65) and (2.25, 1.45) .. (0.4, 1.40) -- cycle;
    \node[anchor=west, fill=white, fill opacity=0.95, text opacity=1, draw=red!55!black, line width=0.45pt,
          rounded corners=1pt, inner sep=1.4pt,
          text=red!65!black, font=\scriptsize\bfseries] at (0.52, 3.06) {Excluded $Z$ \textup{(schematic)}};

    \foreach \ix/\x in {1/1.35, 2/2.8, 3/4.25} {
      \foreach \iy/\y in {1/1.08, 2/2.42, 3/3.78} {
        \draw[green!45!black, fill=green!20!white, line width=0.55pt] (\x, \y) circle (0.28);
        \fill[black!40] (\x, \y) circle (0.9pt);
      }
    }
    \fill[blue!75!black] (1.24, 1.16) circle (2.1pt);
    \fill[green!45!black] (2.83, 0.94) rectangle +(3.8pt, 3.8pt);
    \fill[orange!85!black] (4.16, 1.24) -- ++(-2.3pt,-4.0pt) -- ++(4.6pt,0) -- cycle;

    \fill[orange!85!black] (1.44, 2.58) -- ++(-2.3pt,-4.0pt) -- ++(4.6pt,0) -- cycle;
    \fill[blue!75!black] (2.70, 2.34) circle (2.1pt);
    \fill[green!45!black] (4.28, 2.43) rectangle +(3.8pt, 3.8pt);

    \fill[green!45!black] (1.22, 3.65) rectangle +(3.8pt, 3.8pt);
    \fill[orange!85!black] (2.88, 3.93) -- ++(-2.3pt,-4.0pt) -- ++(4.6pt,0) -- cycle;
    \fill[blue!75!black] (4.20, 3.70) circle (2.1pt);

    \draw[green!45!black, line width=1.1pt] (4.20, 3.70) circle (0.14);
    \draw[->, green!45!black, thick] (5.42, 3.70) -- (4.37, 3.70);
    \node[anchor=west, font=\scriptsize, text=green!35!black, align=left] at (5.45, 3.70) {Grid-ball point\\(one block of $x$)};

    \fill[blue!75!black] (0.50, -0.05) circle (2.1pt); \node[right, font=\scriptsize] at (0.60, -0.05) {$\Lambda_{E_1}$};
    \fill[green!45!black] (1.53, -0.12) rectangle +(3.8pt, 3.8pt); \node[right, font=\scriptsize] at (1.70, -0.05) {$\Lambda_{E_2}$};
    \fill[orange!85!black] (2.70, 0.02) -- ++(-2.3pt,-4.0pt) -- ++(4.6pt,0) -- cycle; \node[right, font=\scriptsize] at (2.82, -0.05) {$\Lambda_{E_3}$};
    \draw[green!45!black, fill=green!20!white] (3.92, -0.05) circle (0.11); \node[right, font=\scriptsize] at (4.09, -0.05) {Grid ball};
  \end{scope}

  \begin{scope}[xshift=8.1cm]
    \node[font=\small\bfseries, anchor=south] at (3.25, 5.18) {(b) Local height gains vs.\ Vojta ceiling};

    \draw[->, thick] (0.3, 0.4) -- (6.35, 0.4) node[right, font=\scriptsize] {Block count $t$};
    \draw[->, thick] (0.3, 0.4) -- (0.3, 4.70) node[above, font=\scriptsize] {Coeff.\ of $\log M$};

    \fill[red!14!white, postaction={pattern=north west lines, pattern color=red!45!black}]
      (3.05, 2.35) -- (5.85, 4.30) -- (5.85, 2.35) -- cycle;

    \draw[black!75, line width=1.1pt, dashed] (0.3, 2.35) -- (5.90, 2.35);
    \node[anchor=south west, font=\scriptsize, text=black!80, align=left] at (0.42, 2.42)
      {Vojta ceiling:\\$(d+1)\gamma_1 + 2 + \alpha_0$};

    \draw[green!45!black, line width=1.4pt] (0.3, 0.4) -- (5.85, 4.30);
    \node[green!35!black, font=\scriptsize\bfseries, rotate=35] at (1.92, 1.22)
      {Net gain $\ge t\,d\beta$};

    \draw[dotted, thick, red!65!black] (3.05, 0.4) -- (3.05, 2.35);
    \fill[red!65!black] (3.05, 2.35) circle (2.2pt);
    \node[below, font=\scriptsize, text=red!65!black] at (3.05, 0.36) {$t_0$};

    \node[fill=white, fill opacity=0.94, text opacity=1, draw=red!65!black, rounded corners=1.5pt,
          inner sep=3pt, font=\scriptsize\bfseries, text=red!65!black, align=center] at (4.92, 2.95)
      {Contradiction\\($t > t_0$)};

    \node[anchor=north west, font=\scriptsize, text=black!72, align=left] at (0.38, -0.14)
      {Gains: $t\log p$ (at $p$) $+ \frac{t}{2}\log\Delta$ (DFT at $q\mid\Delta$)\\
       minus $d(t-1)\log R$ ($\infty$-differences) $\ge t d\beta\log M$.};
  \end{scope}
\end{tikzpicture}%
}
\caption{Geometric mechanism of Theorem~\ref{thm:fields} (Section~\ref{sec:part1}). \textup{(a)} Superposing $N_{\mathrm{fld}} \ge M^{\eta/3}$ congruent Minkowski sublattices $\Lambda_E$ inside one translated box $z + R[0,1]^d$ places a lattice point inside every small ball around the unisolvent $(m_{\mathrm{deg}}+1)^d$ interpolation grid, so a $t$-fold Cartesian tuple $x \in \PP^{dt}$ escapes any proper closed exceptional locus $Z$ (red). \textup{(b)} Because truncated contacts at $Mp$ and the discriminant $\drd(K_{\mathrm{pt}})$ do not grow with $t$, the linear-in-$t$ net local gain $t d\beta \log M$ exceeds the Vojta ceiling once $t > t_0$, yielding a contradiction.}
\label{fig:p1-box}
\end{figure}

\subsection{Local height gains and contradiction}\label{subsec:p1-gains}

We evaluate the lower bound on $h(\cE_0, \tilde{x}) - N^{(1)}(D, \tilde{x})$ place by place over $K_{\mathrm{pt}}$, selecting a linearly independent subset of $\cH$ at each place and invoking Lemma~\ref{lem:p1-local-comp}.

\smallskip
\noindent\textbf{Places above $p$.}
Let $w \mid p$ be any place of $K_{\mathrm{pt}}$. For each block $1 \le j \le t$, the restriction of $w$ to the Galois extension $E_j K_{\mathrm{aux}}$ is a conjugate of the prime $\mathfrak{P}_j$ used in~\eqref{eq:p1-congruence}. Transporting~\eqref{eq:p1-congruence} by an element of $\Gal(E_j K_{\mathrm{aux}}/\Q)$ permutes the coordinates within block $j$ and conjugates the coefficients $\tau^i(c_f)$, yielding a linear form $\phi_{j,w} \in \cH$ supported solely in block $j$ that vanishes modulo $w$ at $x$. Because $p$ is large, $K_{\mathrm{pt}}$ is unramified at $p$, so $|\phi_{j,w}(x)|_w \le p^{-1}$ while $\|x\|_w = 1$. The $t$ forms $\phi_{1,w}, \dots, \phi_{t,w}$ act on disjoint blocks and are therefore linearly independent. Summing over all $w \mid p$ contributes at least $t \log p$ to $h(\cE_0, \tilde{x})$.

\smallskip
\noindent\textbf{Places above large $q \mid \Delta$.}
Let $q \mid \Delta$ be a prime outside $S_{\mathrm{mod}}$ and larger than $d^t$ (in particular unramified in $k_0$), and let $w \mid q$ be a place of $K_{\mathrm{pt}}$ with ramification index $e$ over $\Q_q$. Let $\gamma$ generate the cyclic tame inertia group at $w$, and let $\omega_e$ be the primitive $e$-th root of unity in the residue field of $w$ such that $\gamma(\varpi)/\varpi \equiv \omega_e \pmod w$ for a uniformizer $\varpi$ at $w$. Because $k_0$ is unramified at $q$, the inertia generator $\gamma$ fixes every root of unity in $k_0$, including all discrete Fourier coefficients of arrangement family~(d).

In each block $j$, $\gamma$ permutes the $d$ coordinates (the conjugates of $\alpha_j \in \OO_{E_j}$), decomposing them into disjoint cycles. On a cycle of length $a \mid e$, the $a$ discrete Fourier linear forms $\phi_\nu(x) = \sum_{s=0}^{a-1} \zeta_a^{\nu s} X_{j,i_s}$ ($0 \le \nu < a$) belong to $\cH$, are linearly independent, and satisfy $\gamma(\phi_\nu(x)) = \zeta_a^{-\nu} \phi_\nu(x)$ because $\gamma$ fixes $\zeta_a \in k_0$. Since $x \notin \cH$, every $\phi_\nu(x)$ is a nonzero algebraic integer at $w$; if its discrete valuation is $v_\nu \in \Z_{\ge 0}$, dividing by $\varpi^{v_\nu}$ shows that its $\gamma$-eigenvalue reduces modulo $w$ to $\omega_e^{v_\nu}$. As the $a$ eigenvalues $\zeta_a^{-\nu}$ reduce to the $a$ distinct $a$-th roots of unity in the residue field, the normalized valuations $v_\nu / e$ take values in distinct residue classes modulo $1$ among $\{0, \frac{1}{a}, \dots, \frac{a-1}{a}\}$, so
\[
  \sum_{\nu=0}^{a-1} \frac{v_\nu}{e} \ge 0 + \frac{1}{a} + \cdots + \frac{a-1}{a} = \frac{a-1}{2}.
\]
The Fourier forms across all cycles and all $t$ blocks act on disjoint sets of coordinates and are therefore linearly independent. Within each block $j$, the sum of $(a-1)$ over all cycles of $\gamma$ equals $\ord_q \Delta$ by the tame discriminant formula (as $E_j$ is Galois and tame at $q$). Averaging over $w \mid q$ and summing over all large $q \mid \Delta$ contributes at least $\frac{t}{2}\log \Delta - O(1)$ to $h(\cE_0, \tilde{x})$, since the finitely many omitted small primes divide $\Delta$ to bounded exponents.

\smallskip
\noindent\textbf{Other finite places and truncated contacts.}
At every finite place $w$ not dividing $Mp$ and outside $S_{\mathrm{mod}}$, the inequality $\cE_0 \ge D$ ensures $h_w(\cE_0, \tilde{x})$ covers the local contribution of $N^{(1)}(D, \tilde{x})$. At places above $Mp$, the total truncated count satisfies
\[
  \sum_{w \mid Mp} N_w^{(1)}(D, \tilde{x}) \le \sum_{q \mid Mp} \log q \le \log M + \log p,
\]
since each prime $q$ is counted with normalized weights summing to at most $\log q$.

\smallskip
\noindent\textbf{Archimedean places.}
Let $w \mid \infty$ be an archimedean place of $K_{\mathrm{pt}}$. Because each $E_j/\Q$ is Galois, the embedding $w : K_{\mathrm{pt}} \hookrightarrow \C$ permutes the $d$ conjugates within each block $j$ by some permutation $\tau_{j,w} \in S_d$. Setting $\pi_{j,w} := \tau_{1,w}^{-1} \circ \tau_{j,w}$ for each $2 \le j \le t$ matches $w(X_{j,a}(x))$ with $w(X_{1,\pi_{j,w}(a)}(x))$ at the same original Minkowski embedding. Select the $1 + d(t-1)$ linear forms
\[
  X_0, \qquad X_{j,a} - X_{1,\pi_{j,w}(a)} \quad (2 \le j \le t,\; 1 \le a \le d),
\]
all of which lie in $\cH$. These forms are linearly independent, using $X_0$ and the coordinates of blocks $2, \dots, t$ as pivots. At $w$, we have $|X_0(x)|_w = 1$, while by the common translation $z$ in Section~\ref{subsec:p1-escape}, every difference satisfies $|X_{j,a}(x) - X_{1,\pi_{j,w}(a)}(x)|_w = O_d(R)$. Since all of $h(x)$ is archimedean (as $\|x\|_w = 1$ at all finite $w$), summing over all $w \mid \infty$ contributes at least
\[
  \bigl(1 + d(t-1)\bigr) h(x) - d(t-1) \log R - O(1)
\]
to $h(\cE_0, \tilde{x})$.

\smallskip
\noindent\textbf{Contradiction.}
Inserting the estimates from $p$, $q \mid \Delta$, $\infty$, and the truncated contact bound into~\eqref{eq:p1-main-height}, cancelling $(1 + d(t-1))h(x)$ from $(r+2)h(x) = (dt+2)h(x)$ to leave $(d+1)h(x)$, and applying~\eqref{eq:p1-drd} gives
\[
  t\Bigl(\log p + \tfrac{1}{2}\log \Delta\Bigr) - d(t-1)\log R \le (d+1)h(x) + 2\log M + \log p + O(1).
\]
By~\eqref{eq:p1-scales}, $d\log R = \log P + \frac{1}{2}\log\Delta - d\beta\log M$, so the left-hand side simplifies identically to
\[
  t\Bigl(\log\frac{p}{P} + d\beta\log M\Bigr) + d\log R \ge t d\beta \log M,
\]
because $p \ge P$ and $R \ge 1$. On the other hand, by~\eqref{eq:p1-hx} and $p \le 2P = 2M^{\alpha_0}$, the right-hand side is at most
\[
  \bigl((d+1)\gamma_1 + 2 + \alpha_0\bigr)\log M + O(1).
\]
For unbounded $M$, this contradicts~\eqref{eq:p1-t}, completing the proof of Theorem~\ref{thm:fields}. \qed

\subsection{Proof of Corollary~\ref{cor:field-conseq}}\label{subsec:p1-cor}

\begin{proof}[Proof of Corollary~\ref{cor:field-conseq}]
(i) Taking $M = \Delta$ in Theorem~\ref{thm:fields} gives $O_{d_0,\varepsilon}(\Delta^\varepsilon)$ degree-$d_0$ fields of absolute discriminant $\Delta$; summing over $1 \le \Delta \le X$ gives $O_{d_0,\varepsilon}(X^{1+\varepsilon})$.

(ii) If every nonidentity element in the faithful Galois action on the $d_0$ embeddings has index at least $a$, then at every ramified prime $q$ the tame discriminant exponent (which equals $d_0$ minus the number of inertia orbits, and hence dominates the index of any nonidentity inertia element) is at least $a$, while the Swan conductor is nonnegative. Thus $\rad(|\disc(K/\Q)|) \le X^{1/a}$. Summing Theorem~\ref{thm:fields} over all positive integers $M \le X^{1/a}$ yields $O_{d_0,\varepsilon}(X^{1/a + \varepsilon})$.

(iii) For a degree-$d_0$ field $K$ of absolute discriminant $\Delta$ and a prime $\ell$, nontrivial homomorphisms $\Cl(K) \to \mu_\ell$ cut out cyclic degree-$\ell$ extensions of $K$ unramified at all finite places. Each such extension has absolute degree $d_0\ell$ and rational ramification supported on $\Delta$, and admits at most $\ell - 1$ defining characters. By finite abelian duality and Theorem~\ref{thm:fields}, $|\Cl(K)[\ell]| \ll_{d_0,\ell,\varepsilon} \Delta^\varepsilon$.
\end{proof}

\section{Conductor Upper Bound for Self-Dual and Exceptional Representations}\label{sec:part2}

In this section we prove Theorem~\ref{thm:upper} assuming only the fixed-ramification field bound of Theorem~\ref{thm:fields}. No hypothesis on zeta zeros enters.

\subsection{Reduction to $\Q$ and the exceptional locus}\label{subsec:p2-red}

Put $m := nb = n[F:\Q]$, and for any $n$-dimensional Artin representation $V$ of $G_F$, set $\widetilde{V} := \Ind_F^\Q V$, an $m$-dimensional Artin representation of $G_\Q$. By the conductor-induction formula,
\[
  q(\widetilde{V}) = \Delta_F^n\, q(V).
\]
Induction commutes with contragredients, so $V \cong V^\vee$ implies $\widetilde{V} \cong \widetilde{V}^\vee$. Moreover, the map $[V] \mapsto [\widetilde{V}]$ has fibers of size at most $2^m$: by Frobenius reciprocity and Mackey's theorem, $V$ occurs as a direct summand of $\widetilde{V}|_{G_F}$, whose dimension $m$ bounds the total number of irreducible constituents counted with multiplicity, leaving at most $2^m$ isomorphism classes of subrepresentations.

Fix a finite set $S_0$ of rational primes containing all primes dividing $\Delta_F$, and fix an integer $J_m \ge 2$ at least as large as Jordan's index bound~\cite{Jor78,Col07} in dimension $m$, so that every finite subgroup $G \subset \GL_m(\C)$ contains a normal abelian subgroup $N_{\mathrm{ab}} \trianglelefteq G$ of index $[G : N_{\mathrm{ab}}] \le J_m$.

Write $x := q(\widetilde{V})$. At any rational prime $p$ satisfying $p \parallel x$ (that is, $\ord_p(x) = 1$), the local Artin conductor exponent $\dim(\widetilde{V}/\widetilde{V}^{I_p}) + \Sw_p(\widetilde{V})$ equals $1$. Since $\Sw_p(\widetilde{V}) \ge 0$ and the inertia group $I_p$ acts nontrivially, we must have $\Sw_p(\widetilde{V}) = 0$ and $\dim(\widetilde{V}/\widetilde{V}^{I_p}) = 1$. Hence $I_p$ acts trivially on a hyperplane and through a single nontrivial tame character on a complementary line; this character coincides with $\det(\widetilde{V})|_{I_p}$.

\begin{definition}\label{def:p2-exc}
Call an $m$-dimensional Artin representation $\widetilde{V}$ of $G_\Q$ \emph{exceptional} if at every rational prime $p \notin S_0$ with $p \parallel q(\widetilde{V})$, the tame inertial character $\det(\widetilde{V})|_{I_p}$ has order at most $J_m$.
\end{definition}

Every self-dual representation $\widetilde{V} \cong \widetilde{V}^\vee$ is exceptional, because $\det(\widetilde{V}) = \det(\widetilde{V}^\vee) = \det(\widetilde{V})^{-1}$ has order at most $2 \le J_m$.

\subsection{Clifford decomposition and determinant recovery}\label{subsec:p2-clifford}

Fix an integer $x \ge 1$ and an auxiliary tolerance $\delta_1 > 0$ (to be taken small in terms of $\varepsilon$). We count isomorphism classes of exceptional $m$-dimensional Artin representations $\widetilde{V}$ of $G_\Q$ with $q(\widetilde{V}) = x$.

Let $G \subset \GL_m(\C)$ be the finite image of $\widetilde{V}$, let $N_{\mathrm{ab}} \trianglelefteq G$ be a normal abelian subgroup of index at most $J_m$, and let $K_{\mathrm{ab}}/\Q$ be the Galois extension cut out by $G / N_{\mathrm{ab}}$. Then $[K_{\mathrm{ab}}:\Q] \le J_m$ and $K_{\mathrm{ab}}$ is unramified outside the prime divisors of $x$, so Theorem~\ref{thm:fields} allows at most $O_{m,\delta_1}(x^{\delta_1})$ choices for $K_{\mathrm{ab}}$.

Decompose $\widetilde{V} = \bigoplus_{i=1}^k \widetilde{V}_i$ into an ordered list of irreducible summands (allowing repetition, with $k \le m$). On each irreducible summand $\widetilde{V}_i$, the distinct $N_{\mathrm{ab}}$-weights form a single transitive $G$-orbit (as the sum of weight spaces over an orbit is $G$-stable). Pick one weight $\lambda_i$ of $N_{\mathrm{ab}}$ occurring in $\widetilde{V}_i$, with weight space $W_i$ of dimension $e_i \ge 1$. Its stabilizer in $G$ pulls back to $G_{K_i}$ for a subfield $K_i \subseteq K_{\mathrm{ab}}$, and Clifford theory gives $\widetilde{V}_i \cong \Ind_{K_i}^\Q W_i$. Writing $\Delta_i := |\disc(K_i/\Q)|$ and $\fc_i := \ff(W_i)$ for the finite Artin conductor ideal of $W_i$ over $K_i$, the Artin conductor formula for induction and direct sums yields
\begin{equation}\label{eq:p2-cond-prod}
  x = \prod_{i=1}^k \Delta_i^{e_i}\,\N_{K_i/\Q}(\fc_i).
\end{equation}
Once $K_{\mathrm{ab}}$ is fixed, there are $O_m(1)$ possible tuples $((K_i, e_i))_{i=1}^k$, and by~\eqref{eq:p2-cond-prod} and the divisor bound in bounded-degree number fields, at most $O_{m,\delta_1}(x^{\delta_1})$ choices for the tuple of conductor ideals $(\fc_i)_{i=1}^k$.

Now put $\theta_i := \det W_i$, a one-dimensional Artin representation of $G_{K_i}$. On every ramification group of $K_i$ (including wild higher ramification groups), the codimension of invariants of $\det W_i$ is at most that of $W_i$, so $\ff(\theta_i) \mid \fc_i$.

\begin{lemma}[Recovering summands from determinants]\label{lem:p2-recover}
Given $K_{\mathrm{ab}}$, $((K_i, e_i, \fc_i))_{i=1}^k$, and the determinant characters $(\theta_i)_{i=1}^k$, there are at most $O_{m,\delta_1}(x^{\delta_1})$ possibilities for the isomorphism class of $\widetilde{V}$.
\end{lemma}

\begin{proof}
Pull $\lambda_i$ back to a character of $G_{K_{\mathrm{ab}}}$. Since $W_i|_{G_{K_{\mathrm{ab}}}}$ is scalar of dimension $e_i$ with eigencharacter $\lambda_i$, we have $\theta_i|_{G_{K_{\mathrm{ab}}}} = \lambda_i^{e_i}$. Once $\theta_i$ is fixed, any two candidates for $\lambda_i$ on $G_{K_{\mathrm{ab}}}$ differ by a character $\eta_i$ of order dividing $e_i$ that is unramified outside all rational primes dividing $x$ (as both candidates arise from restrictions of representations unramified outside $x$). The cyclic extension of $K_{\mathrm{ab}}$ cut out by $\eta_i$ has absolute degree at most $J_m e_i$ and rational ramification supported on $x$; by Theorem~\ref{thm:fields}, there are at most $O_{m,\delta_1}(x^{\delta_1/m})$ possibilities for $\eta_i$ (including the at most $e_i$ characters per cyclic extension). Once $\lambda_i$ is fixed, Frobenius reciprocity shows that $\widetilde{V}_i$ appears as an irreducible constituent of $\Ind_{K_{\mathrm{ab}}}^\Q \lambda_i$, which has dimension $[K_{\mathrm{ab}}:\Q] \le J_m$ and therefore at most $J_m$ irreducible constituents. Multiplying over $1 \le i \le k$ proves the lemma (with no bound imposed on the orders of the weights $\lambda_i$ themselves).
\end{proof}

\subsection{Counting determinants and summing over conductors}\label{subsec:p2-count}

It remains to count the tuples of characters $(\theta_i)_{i=1}^k$ with $\ff(\theta_i) \mid \fc_i$. By global class field theory, once the restriction of each $\theta_i$ to the finite local unit groups $\OO_{K_i, w}^\times$ is specified at every finite place $w \mid \fc_i$, the remaining freedom is a character of the narrow class group $\Cl^+(K_i)$, whose size is $O_{m,\delta_1}(\Delta_i^{1/2+\delta_1})$ by Minkowski's bound and the ideal divisor estimate.

At any finite place $w$ of $K_i$ with $\ord_w(\fc_i) = b_w \ge 1$, the quotient $\OO_{K_i,w}^\times / (1 + \varpi_w^{b_w}\OO_{K_i,w})$ has cardinality $(\N w - 1)(\N w)^{b_w - 1} < (\N w)^{b_w}$, allowing at most $(\N w)^{b_w}$ local character choices (including at wild places). For any prime power $p^a \parallel x$, combining the local unit choices above $p$ across all $i$ with the $p$-part of $\prod_{i=1}^k \sqrt{\Delta_i}$ costs at most
\[
  \prod_{i=1}^k p^{\frac{1}{2}\ord_p(\Delta_i) + \ord_p(\N \fc_i)}
  \le \prod_{i=1}^k p^{e_i \ord_p(\Delta_i) + \ord_p(\N \fc_i)} = p^a
\]
by~\eqref{eq:p2-cond-prod}. Already, multiplying over all $p^a \parallel x$ and summing over $x \le X$ (with $\delta_1$ small) gives the unrestricted total bound $A(X) \ll_{F,n,\varepsilon} X^{2+\varepsilon}$ (proving the final claim of Theorem~\ref{thm:upper}).

For exceptional representations, the local cost at every singly-occurring prime $p \parallel x$ outside $S_0$ improves from $p$ to $O_{J_m}(\sqrt{p})$:
\begin{itemize}
  \item \emph{Case 1: $p \mid \Delta_i$ for some $i$.} By~\eqref{eq:p2-cond-prod}, $p$ divides a unique $\Delta_i$ to power $1$ with $e_i = 1$, and every $W_j$ is unramified above $p$. There is $1$ local unit choice and the $p$-part of $\prod \sqrt{\Delta_j}$ is $\sqrt{p}$.
  \item \emph{Case 2: $p \nmid \Delta_i$ for all $i$.} By~\eqref{eq:p2-cond-prod}, precisely one ideal $\fc_i$ is divisible by a prime $w \mid p$, and necessarily $\ord_w(\fc_i) = 1$ and $\N w = p$ (so $K_{i,w} = \Q_p$), while every other local induction term over places above $p$ is unramified (even at places of residue degree $> 1$). Since the restriction of $\widetilde{V} = \bigoplus_j \Ind_{K_j}^\Q W_j$ to $G_{\Q_p}$ is the direct sum of local inductions over places above $p$, the restriction of $\theta_i$ to $\OO_{K_i,w}^\times = \Z_p^\times$ coincides under local reciprocity with $\det(\widetilde{V})|_{I_p}$. Because $\widetilde{V}$ is exceptional and $p \notin S_0$, this tame character has order at most $J_m$, leaving at most $\sum_{j=1}^{J_m} j$ possibilities by cyclicity of $\F_p^\times$.
\end{itemize}
The finitely many primes $p \in S_0$ with $p \parallel x$ cost only a fixed factor depending on $S_0, m$.

Factor $x = u_{\mathrm{sf}} v_{\mathrm{sq}}$, where $u_{\mathrm{sf}}$ is the product of all primes with $p \parallel x$ and $v_{\mathrm{sq}}$ is squarefull. Absorbing the bounded factor $O_{J_m}(1)$ per prime divisor of $u_{\mathrm{sf}}$ into $x^{\varepsilon/4}$ and choosing $\delta_1$ sufficiently small in terms of $\varepsilon$, the number of exceptional $m$-dimensional representations with conductor $x$ is $O_{F,n,\varepsilon}(x^{\varepsilon/2} u_{\mathrm{sf}}^{1/2} v_{\mathrm{sq}})$. Summing over $x = u_{\mathrm{sf}} v_{\mathrm{sq}} \le X$, bounding $x^{\varepsilon/2} \le X^{\varepsilon/2}$ and summing $u_{\mathrm{sf}} \le X / v_{\mathrm{sq}}$ first yields
\begin{align}
  \#\bigl\{\widetilde{V}\text{ exceptional} : q(\widetilde{V}) \le X\bigr\}
  &\ll_{F,n,\varepsilon} X^{\varepsilon/2} \sum_{\substack{v_{\mathrm{sq}} \le X \\ \text{squarefull}}} v_{\mathrm{sq}} \left(\frac{X}{v_{\mathrm{sq}}}\right)^{3/2}
  = X^{3/2 + \varepsilon/2} \sum_{\substack{v_{\mathrm{sq}} \le X \\ \text{squarefull}}} v_{\mathrm{sq}}^{-1/2} \nonumber \\
  &\le X^{3/2 + \varepsilon} \sum_{v_{\mathrm{sq}}\text{ squarefull}} v_{\mathrm{sq}}^{-1/2 - \varepsilon/2}
  \ll_{F,n,\varepsilon} X^{3/2 + \varepsilon}, \label{eq:p2-sqfull}
\end{align}
since every squarefull integer has the form $a^2 b^3$ and $\sum_{a,b \ge 1} a^{-1-\varepsilon} b^{-3/2-3\varepsilon/2} < \infty$. Since every self-dual $V$ has self-dual (hence exceptional) induction $\widetilde{V}$ and fibers have size at most $2^m$, this proves~\eqref{eq:upper-sd}.

\subsection{Generic irreducibles and unique transitive systems of lines}\label{subsec:p2-lines}

To finish Theorem~\ref{thm:upper}, let $V$ be an irreducible $n$-dimensional Artin representation of $G_F$ (note that for $n = 1$, $V$ itself is trivially its unique transitive system of lines). Suppose that $\widetilde{V} = \Ind_F^\Q V$ is \emph{not} exceptional. We prove that $V$ admits a unique transitive system of lines, so that every irreducible lacking one lies in the exceptional count~\eqref{eq:p2-sqfull}.

Because $\widetilde{V}$ is not exceptional, there exists a prime $p \notin S_0$ with $p \parallel q(\widetilde{V})$ such that an inertia element $g_0 \in I_p$ acts on $\widetilde{V}$ as a complex reflection of order $h > J_m \ge 2$ (that is, $g_0$ has a single nontrivial eigenline $\Lambda_0 \subset \widetilde{V}$ with eigenvalue of order $h$, and fixes a complementary hyperplane pointwise). Since $p \notin S_0$, $p$ is unramified in $F$, so $I_p$ acts trivially on the $G_\Q$-cosets of $G_F$ and preserves every $F$-coset block in $\widetilde{V} = \bigoplus_{\tau \in G_\Q/G_F} \tau V$. Hence the unique nontrivial eigenline $\Lambda_0$ lies inside a single block $V_0 = \tau_0 V$.

By irreducibility of $V$, the orbit of $\Lambda_0$ under the block stabilizer $\Stab_{G_\Q}(V_0) = \tau_0 G_F \tau_0^{-1}$ spans $V_0$, and consequently the $G_\Q$-translates of $\Lambda_0$ span $\widetilde{V}$. Any $G_\Q$-equivariant endomorphism of $\widetilde{V}$ must preserve the unique nontrivial eigenline $\Lambda_0$ of $g_0$, hence acts by a scalar on $\Lambda_0$ and therefore by the same scalar on all of $\widetilde{V}$, proving that $\widetilde{V}$ is irreducible.

Let $N_{\mathrm{ab}} \trianglelefteq G$ be a normal abelian subgroup of index at most $J_m$. Because $g_0$ has order $h > J_m$, its image in $G/N_{\mathrm{ab}}$ has order $d_1 \le J_m < h$, so the nonidentity power $g_0^{d_1} \in N_{\mathrm{ab}}$ is again a reflection with the exact same one-dimensional nontrivial eigenspace $\Lambda_0$. Hence $\Lambda_0$ is contained in a single $N_{\mathrm{ab}}$-weight space, which must therefore be one-dimensional; by irreducibility of $\widetilde{V}$ and Clifford transitivity, \emph{every} $N_{\mathrm{ab}}$-weight space of $\widetilde{V}$ is a line. Restricting to the block $V_0$, the orbit of $\Lambda_0$ under $\Stab_{G_\Q}(V_0)$ is a transitive direct sum of lines spanning $V_0$.

To prove uniqueness, let $\mathcal{M}$ be \emph{any} transitive system of lines in $V_0$ permuted by $\Stab_{G_\Q}(V_0)$ (note that $g_0 \in I_p \subset \Stab_{G_\Q}(V_0)$). If $g_0$ did not fix every line in $\mathcal{M}$, then because $\dim(\mathrm{im}(g_0 - \mathrm{id})) = 1$, the permutation of $\mathcal{M}$ induced by $g_0$ could have at most one nontrivial cycle, necessarily a transposition swapping two lines $L_1, L_2 \in \mathcal{M}$ while fixing all other lines in $\mathcal{M}$ pointwise. On $L_1 \oplus L_2$, the matrix of $g_0$ would be $\bigl(\begin{smallmatrix} 0 & \alpha \\ \beta & 0 \end{smallmatrix}\bigr)$, which has eigenvalue $1$ only when $\alpha\beta = 1$, forcing $g_0^2 = \mathrm{id}$ and contradicting $h > J_m \ge 2$. Therefore $g_0$ acts diagonally on $\mathcal{M}$; since $\Lambda_0$ is its unique nontrivial eigenline, $\Lambda_0$ must belong to $\mathcal{M}$, and hence $\mathcal{M}$ coincides with the $\Stab_{G_\Q}(V_0)$-orbit of $\Lambda_0$. Conjugating back by $\tau_0^{-1}$ shows that $V$ admits a unique transitive system of lines (in particular, $V$ is monomial).

This completes the proof of Theorem~\ref{thm:upper} for both populations. \qed

\section{Many Irreducible Representations over Every Number Field}\label{sec:part3}

In this section we prove Theorem~\ref{thm:lower}, obtaining $\Airr(X) \gg_{F,n,g} X^{3/2+g}$ for every $0 < g < \delta := \frac{1}{100b}$, where $b = [F:\Q]$. Throughout, Input~B is used only for the cyclotomic extensions $L_\ell = F(\zeta_\ell)$ at sufficiently large primes $\ell$. To keep the exponent independent of $n$, we first construct a dense supply of degree-one primes of $F$ with smooth shifted predecessors, and only afterward choose an inducing cyclic extension $K/F$ of degree $n$ from a fixed finite list.

\subsection{Degree-one primes of $F$ with smooth predecessors}\label{subsec:p3-primes}

Set
\[
  \delta := \frac{1}{100b}, \qquad \theta := \frac{1}{2} - \delta, \qquad \theta_0 := \frac{1}{2} - 1.05\delta.
\]
Note that $0 < \delta \le \frac{1}{100}$, so $\theta_0 \ge 0.4895$ and $\theta \ge 0.49$. Following the shifted-prime framework of Ambrose~\cite{Amb14} (who studied smooth shifted primes in connection with Rohrlich's problem and indices of reductions of finitely generated groups), we give a self-contained, fully explicit proof that specifies the exact hypotheses and dependence on $b$.

\begin{proposition}[Smooth-predecessor prime supply]\label{prop:p3-supply}
Assume Input~B for the fields $L_\ell = F(\zeta_\ell)$ at sufficiently large primes $\ell$. Then for all sufficiently large $T$, there are $\gg_F T / \log T$ rational primes $p \in (T/100, T]$ admitting a degree-one prime of $F$ above $p$ and having every prime factor of $p - 1$ at most $T^\theta$.
\end{proposition}

\begin{proof}
Consider pairs $(\fp, \ell)$, where $\fp$ is a degree-one prime of $F$ lying over a rational prime $p \in (T/100, T]$ and $\ell$ is a prime dividing $p - 1$ in the interval
\[
  T^{\theta_0} < \ell \le T^\theta.
\]
Define the reciprocal sum
\[
  \Sigma_T := \sum_{T^{\theta_0} < \ell \le T^\theta} \frac{1}{\ell - 1}.
\]
By Mertens' theorem, $\Sigma_T \to \log(\theta/\theta_0) > 0$ as $T \to \infty$ (with $b$ fixed).

Fix a prime $\ell \in (T^{\theta_0}, T^\theta]$ and put $L_\ell := F(\zeta_\ell)$. For sufficiently large $T$, $\ell$ is unramified in $F$, so total ramification of $\ell$ in $\Q(\zeta_\ell)$ gives $[L_\ell : F] = \ell - 1$ and $[L_\ell : \Q] = b(\ell - 1)$. By the compositum discriminant inequality, $\log|\disc(L_\ell/\Q)| \ll_F \ell \log \ell$. Under Input~B for $\zeta_{L_\ell}(s)$, applying the explicit Chebotarev bound of Greni\'e and Molteni~\cite[Theorem~1.1]{GM19} to the trivial extension $L_\ell / L_\ell$ gives the prime-ideal Chebyshev sum
\[
  \sum_{\substack{\mathfrak{P} \subset \OO_{L_\ell},\, k \ge 1 \\ T/100 < \N(\mathfrak{P})^k \le T}} \log \N(\mathfrak{P})
  = 0.99\, T + O_F\bigl(\ell \sqrt{T} \log^2 T\bigr).
\]
Terms with $k f(\mathfrak{P}/p) \ge 2$ lie over rational primes $p \le \sqrt{T}$ and contribute at most $[L_\ell:\Q]\sqrt{T}\log T = O_F(\ell \sqrt{T}\log T)$. For large $T$, no prime in $(T/100, T]$ ramifies in $L_\ell$; a degree-one prime $\fp$ of $F$ above $p$ splits completely into $\ell - 1$ degree-one primes of $L_\ell$ if and only if $\ell \mid p - 1$, and conversely every degree-one prime of $L_\ell$ of norm in $(T/100, T]$ arises in such a packet of size $\ell - 1$. Dividing by $\ell - 1$ gives, for each $\ell \in (T^{\theta_0}, T^\theta]$,
\[
  \sum_{\substack{(\fp,\ell) \\ T/100 < \N(\fp) \le T}} \log \N(\fp)
  = \frac{0.99\,T}{\ell - 1} + O_F\bigl(\sqrt{T}\log^2 T\bigr).
\]
Summing over $\ell \le T^\theta$ produces an aggregate error $O_F(T^{1/2 + \theta}\log T) = O_F(T^{1-\delta}\log T) = o_F(T) = o_F(\Sigma_T T)$ (as $\pi(T^\theta) \ll T^\theta / \log T$). Dropping the weight $\log \N(\fp) \le \log T$ yields at least
\begin{equation}\label{eq:p3-total-pairs}
  \bigl(0.99 - o_F(1)\bigr) \Sigma_T \frac{T}{\log T}
\end{equation}
pairs $(\fp, \ell)$.

It remains to remove the \emph{bad pairs} for which $p - 1$ has a prime factor $r > T^\theta$. For any bad pair, write $p - 1 = h \ell r$. Since $p, \ell, r$ are odd primes (for large $T$), $h$ is even; moreover, $h \le T / (\ell r) < T^{1 - \theta - \theta_0} = T^{2.05\delta} =: H_{\mathrm{cof}}$. Because $2.05\delta \le 0.0205 < 0.4895 \le \theta_0$, we have $h < \ell$ for large $T$, so $\gcd(h, \ell) = 1$ and $\varphi(h\ell) = \varphi(h)(\ell - 1)$.

Put $m_{\mathrm{bad}} := h\ell$ and $Y_{\mathrm{sv}} := T / m_{\mathrm{bad}}$. Since $\ell \le T^\theta$ and $h \le T^{2.05\delta}$, we have
\[
  T^{0.4895} \le T^{\theta_0} \le Y_{\mathrm{sv}} \le T^{1 - \theta_0} \le T^{0.5105}.
\]
By Lemma~\ref{lem:p3-selberg} below, for each fixed even $h \le H_{\mathrm{cof}}$ and each $\ell \in (T^{\theta_0}, T^\theta]$, the number of primes $r \in (T^\theta, Y_{\mathrm{sv}}]$ with $m_{\mathrm{bad}} r + 1$ also prime is at most
\begin{equation}\label{eq:p3-bad-fixed}
  \frac{34\, T}{\varphi(m_{\mathrm{bad}}) \log^2 T}
\end{equation}
for all sufficiently large $T$.

For the even cofactors $h \le H_{\mathrm{cof}}$, writing $h = 2j$ gives $\frac{1}{\varphi(2j)} = \frac{1}{j}\prod_{q \mid j,\, q\text{ odd}}(1 - 1/q)^{-1}$. Expanding the product over odd squarefree divisors of $j$ and using the harmonic bound $\sum_{j \le H_{\mathrm{cof}}/2} 1/j \le 1 + \log H_{\mathrm{cof}}$ gives
\begin{align*}
  \sum_{\substack{h \le H_{\mathrm{cof}} \\ h\text{ even}}} \frac{1}{\varphi(h)}
  &\le (1 + \log H_{\mathrm{cof}}) \prod_{q \ge 3\text{ prime}} \!\left(1 + \frac{1}{q(q-1)}\right) \\
  &\le (1 + \log H_{\mathrm{cof}}) \exp\!\left(\sum_{k=1}^\infty \frac{1}{(2k+1)(2k)}\right)
  = (1 + \log H_{\mathrm{cof}}) \exp(1 - \log 2).
\end{align*}
Since $2.05 \cdot \frac{e}{2} = 2.7862\ldots < 2.85$ and $\log H_{\mathrm{cof}} = 2.05\delta \log T$, for all sufficiently large $T$ this cofactor sum is at most $2.85\,\delta \log T$.

Each rational prime $p$ lies below at most $b$ degree-one primes $\fp$ of $F$. Multiplying~\eqref{eq:p3-bad-fixed} by $b$, using $\varphi(m_{\mathrm{bad}}) = \varphi(h)(\ell - 1)$, and summing over even $h \le H_{\mathrm{cof}}$ and $\ell \in (T^{\theta_0}, T^\theta]$ bounds the total number of bad pairs by
\[
  34 \cdot 2.85 \cdot b\delta \cdot \Sigma_T \frac{T}{\log T} = 0.969\, \Sigma_T \frac{T}{\log T}.
\]
Subtracting from~\eqref{eq:p3-total-pairs} leaves at least $(0.021 - o_F(1))\Sigma_T T/\log T \gg_F T/\log T$ good pairs $(\fp, \ell)$. Finally, since $3\theta_0 \ge 1.4685 > 1$, any $p \le T$ has at most two prime divisors $\ell > T^{\theta_0}$ of $p - 1$, so each rational prime $p$ appears in at most $2b$ good pairs. Dividing by $2b$ completes the proof of Proposition~\ref{prop:p3-supply}.
\end{proof}

\begin{remark}\label{rem:p3-bv}
The proof of Proposition~\ref{prop:p3-supply} uses Input~B only to obtain a signed total error $o_F(T)$ summed over $\ell \in (T^{\theta_0}, T^\theta]$. Over $F = \Q$, the classical Bombieri--Vinogradov theorem already supplies this average unconditionally (matching the shifted-prime framework of Ambrose~\cite{Amb14} over $\Q$), and more generally Murty and Petersen~\cite[Corollary~4.2]{MP13} establish an unconditional Bombieri--Vinogradov theorem for arbitrary number fields with distribution level $T^{1/\max\{b-2,2\}-\varepsilon}$, which already reaches level $T^{1/2-\varepsilon}$ and dispenses with Input~B whenever $b = [F:\Q] \le 4$. Moreover, when $F/\Q$ is abelian, Ambrose's stronger smoothness range~\cite{Amb14} feeds directly into Section~\ref{subsec:p3-induce} to yield larger power savings than $1/(100b)$. For general non-abelian number fields of degree $b \ge 5$, however, the ideal modulus $\ell\OO_F$ has norm $\ell^b$ and current unconditional averages fall short of level $T^{1/2}$ in the rational parameter $\ell$; an unconditional Bombieri--Vinogradov-type average of level arbitrarily close to $\tfrac{1}{2}$ in $\ell$ for degree-one primes of $F$ with $\N_{F/\Q}(\fp) \equiv 1 \pmod{\ell}$ would remove Input~B for all $b \ge 5$ as well.
\end{remark}

\subsection{Explicit Selberg upper-bound sieve and radical grouping}\label{subsec:p3-selberg}

\begin{lemma}[Explicit Selberg bound for $u(m_{\mathrm{bad}} u + 1)$]\label{lem:p3-selberg}
Let $m_{\mathrm{bad}}$ be a positive even integer and let $Y_{\mathrm{sv}} = T / m_{\mathrm{bad}}$ satisfy $T^{0.4895} \le Y_{\mathrm{sv}} \le T^{0.5105}$. Then for all sufficiently large $T$ \textup{(}uniformly in $m_{\mathrm{bad}}$\textup{)}, the number of primes $r \in (T^{0.49}, Y_{\mathrm{sv}}]$ such that $m_{\mathrm{bad}} r + 1$ is also prime is at most $\frac{34\, T}{\varphi(m_{\mathrm{bad}})\log^2 T}$.
\end{lemma}

\begin{proof}
Set $z_{\mathrm{sv}} := \sqrt{Y_{\mathrm{sv}}} / (\log Y_{\mathrm{sv}})^5$. Because $Y_{\mathrm{sv}} \le T^{0.5105}$, we have $z_{\mathrm{sv}} < T^{0.26} < \min(r,\, m_{\mathrm{bad}} r + 1)$ for large $T$, so every counted integer $u = r \le Y_{\mathrm{sv}}$ satisfies $\gcd(u(m_{\mathrm{bad}} u + 1), \prod_{q \le z_{\mathrm{sv}}} q) = 1$.

For each prime $q$, let $\nu(q)$ be the number of residue classes $u \pmod q$ with $u(m_{\mathrm{bad}} u + 1) \equiv 0 \pmod q$, so $\nu(q) = 1$ if $q \mid m_{\mathrm{bad}}$ and $\nu(q) = 2$ if $q \nmid m_{\mathrm{bad}}$. Because $m_{\mathrm{bad}}$ is even, $\nu(2) = 1 < 2$, hence $0 < f(q) := \nu(q)/q < 1$ for every prime $q$. Define $w(q) := \frac{f(q)}{1 - f(q)} = \frac{\nu(q)}{q - \nu(q)}$ and extend $f$ and $w$ multiplicatively to squarefree positive integers. Put
\[
  G_{\mathrm{sv}}(z_{\mathrm{sv}}) := \sum_{\substack{d \le z_{\mathrm{sv}} \\ d\text{ squarefree}}} w(d).
\]
For real weights $\lambda_d$ supported on squarefree $d \le z_{\mathrm{sv}}$ with $\lambda_1 = 1$, every sifted $u \le Y_{\mathrm{sv}}$ contributes $1$ to $\bigl(\sum_{d \mid u(m_{\mathrm{bad}} u + 1)} \lambda_d\bigr)^2$. Summing over all $1 \le u \le Y_{\mathrm{sv}}$, writing $a_d := \lambda_d f(d)$, and using $1/f(\gcd(d,e)) = \sum_{j \mid d,\, j \mid e} 1/w(j)$ on squarefree integers gives the main term
\[
  Y_{\mathrm{sv}} \sum_{\substack{d,e \le z_{\mathrm{sv}} \\ \text{squarefree}}} \frac{a_d a_e}{f(\gcd(d,e))}
  = Y_{\mathrm{sv}} \sum_{\substack{j \le z_{\mathrm{sv}} \\ \text{squarefree}}} \frac{1}{w(j)} \Biggl(\sum_{j \mid d} a_d\Biggr)^{\!2}.
\]
Setting $\sum_{j \mid d} a_d = \mu(j) w(j) / G_{\mathrm{sv}}(z_{\mathrm{sv}})$ and applying M\"obius inversion on the divisor-closed support $d \le z_{\mathrm{sv}}$ gives $\lambda_1 = 1$, main term $Y_{\mathrm{sv}} / G_{\mathrm{sv}}(z_{\mathrm{sv}})$, and
\[
  |\lambda_d| = \frac{w(d)}{f(d)} \cdot \frac{1}{G_{\mathrm{sv}}(z_{\mathrm{sv}})} \sum_{\substack{k \le z_{\mathrm{sv}}/d\text{ squarefree} \\ (k,d)=1}} w(k) \le 1,
\]
because $w(d)/f(d) = \prod_{q \mid d}(1 + w(q))$ expands over all divisors $d' \mid d$, and every product $d'k$ is squarefree, at most $z_{\mathrm{sv}}$, and occurs at most once in $G_{\mathrm{sv}}(z_{\mathrm{sv}})$. For each squarefree least common multiple $D_{\mathrm{lcm}} = \lcm(d,e) \le z_{\mathrm{sv}}^2$, there are at most $3^{\omega(D_{\mathrm{lcm}})}$ ordered pairs $(d,e)$ and the Chinese remainder congruence error is at most $\nu(D_{\mathrm{lcm}}) \le 2^{\omega(D_{\mathrm{lcm}})}$. Comparing $6^{\omega(D_{\mathrm{lcm}})}$ with the sixfold divisor function bounds the total remainder by $O(z_{\mathrm{sv}}^2(1 + \log z_{\mathrm{sv}})^5) = O(Y_{\mathrm{sv}} / (\log Y_{\mathrm{sv}})^5)$, uniformly in $m_{\mathrm{bad}}$.

To bound $G_{\mathrm{sv}}(z_{\mathrm{sv}})$ from below with an explicit constant, consider
\[
  B_{m_{\mathrm{bad}}}(z_{\mathrm{sv}}) := \sum_{\substack{uv \le z_{\mathrm{sv}} \\ (u, m_{\mathrm{bad}})=1}} \frac{1}{uv}.
\]
Group all pairs $(u,v)$ by the squarefree radical $d = \rad(uv) \le z_{\mathrm{sv}}$, and drop the constraint $uv \le z_{\mathrm{sv}}$ within each radical class. At a prime $q \mid d$ with $q \mid m_{\mathrm{bad}}$, only $v$ can carry powers of $q$, contributing $\sum_{j \ge 1} q^{-j} = \frac{1}{q-1} = w(q)$. At a prime $q \mid d$ with $q \nmid m_{\mathrm{bad}}$ (hence $q \ge 3$), both $u$ and $v$ may carry powers of $q$, contributing
\[
  \sum_{i+j \ge 1} q^{-(i+j)} = \Bigl(1 - \frac{1}{q}\Bigr)^{-2} - 1 = \frac{2q - 1}{(q-1)^2} \le \frac{2}{q - 2} = w(q),
\]
since $2(q-1)^2 - (2q-1)(q-2) = q > 0$. The empty radical $d = 1$ contributes $1 = w(1)$. Hence $G_{\mathrm{sv}}(z_{\mathrm{sv}}) \ge B_{m_{\mathrm{bad}}}(z_{\mathrm{sv}})$. On the other hand, writing any $u \ge 1$ uniquely as $u = a u'$ with $\rad(a) \mid m_{\mathrm{bad}}$ and $(u', m_{\mathrm{bad}}) = 1$ gives
\[
  B_1(z_{\mathrm{sv}}) = \sum_{\rad(a) \mid m_{\mathrm{bad}}} \frac{1}{a}\, B_{m_{\mathrm{bad}}}(z_{\mathrm{sv}}/a)
  \le B_{m_{\mathrm{bad}}}(z_{\mathrm{sv}}) \sum_{\rad(a) \mid m_{\mathrm{bad}}} \frac{1}{a}
  = \frac{m_{\mathrm{bad}}}{\varphi(m_{\mathrm{bad}})}\, B_{m_{\mathrm{bad}}}(z_{\mathrm{sv}}),
\]
whence
\[
  G_{\mathrm{sv}}(z_{\mathrm{sv}}) \ge \frac{\varphi(m_{\mathrm{bad}})}{m_{\mathrm{bad}}} \sum_{uv \le z_{\mathrm{sv}}} \frac{1}{uv}
  \ge \frac{\varphi(m_{\mathrm{bad}})}{m_{\mathrm{bad}}} \sum_{u \le z_{\mathrm{sv}}} \frac{\log(z_{\mathrm{sv}}/u)}{u}
  \ge \frac{\varphi(m_{\mathrm{bad}})}{m_{\mathrm{bad}}} \frac{(\log z_{\mathrm{sv}})^2}{2},
\]
comparing the decreasing function $u^{-1}\log(z_{\mathrm{sv}}/u)$ with its integral on $[1, z_{\mathrm{sv}}]$. Since $\log z_{\mathrm{sv}} = (\frac{1}{2} - o(1))\log Y_{\mathrm{sv}}$ uniformly for $Y_{\mathrm{sv}} \ge T^{0.4895}$ and $Y_{\mathrm{sv}} = T / m_{\mathrm{bad}}$, the Selberg bound yields at most
\[
  \frac{8 + o(1)}{(\log Y_{\mathrm{sv}})^2}\frac{T}{\varphi(m_{\mathrm{bad}})} + O\!\left(\frac{Y_{\mathrm{sv}}}{(\log Y_{\mathrm{sv}})^5}\right)
  \le \left(\frac{8}{0.4895^2} + o(1)\right) \frac{T}{\varphi(m_{\mathrm{bad}})\log^2 T}.
\]
Because $8 / 0.4895^2 = 33.3875\ldots < 34$, this is at most $34\, T / (\varphi(m_{\mathrm{bad}})\log^2 T)$ for all sufficiently large $T$.
\end{proof}

\subsection{Finite cyclic inducing family and global-unit cancellation}\label{subsec:p3-induce}

We now complete the proof of Theorem~\ref{thm:lower}. For each rational prime $p \in (T/100, T]$ supplied by Proposition~\ref{prop:p3-supply}, fix one degree-one prime $\fp$ of $F$ above $p$.

\begin{lemma}[Finite cyclic covering family]\label{lem:p3-cyclic}
For any number field $F$ and any integer $n \ge 1$, there exists a finite list $\mathcal{K}_{F,n}$ of cyclic extensions $K/F$ of degree $n$ such that every finite prime $\fp$ of $F$ outside a fixed finite set splits completely in at least one $K \in \mathcal{K}_{F,n}$.
\end{lemma}

\begin{proof}
If $n = 1$, take $\mathcal{K}_{F,1} = \{F\}$. For $n \ge 2$, choose two distinct rational primes $q_1, q_2 \equiv 1 \pmod n$ unramified in $F$, and let $E_j \subset \Q(\zeta_{q_j})$ ($j=1,2$) be the unique cyclic degree-$n$ subfield of conductor $q_j$. The compositum $E_1 E_2/\Q$ has Galois group $C_n \times C_n$ generated by the inertia groups at $q_1$ and $q_2$. Its intersection with $F$ is unramified at both $q_1$ and $q_2$ and therefore equals $\Q$; hence $M_{\mathrm{cyc}} := F E_1 E_2$ satisfies $\Gal(M_{\mathrm{cyc}}/F) \cong C_n \times C_n$.

Every element $\sigma \in C_n \times C_n$ lies in the kernel of some surjective homomorphism $\psi : C_n \times C_n \to C_n$: indeed, by the Chinese remainder theorem it suffices to check each prime-power factor $(\Z/q^e\Z)^2$; if $(u,v) \in (\Z/q^e\Z)^2$ is nonzero, dividing by $\gcd(u,v,q^e)$ produces a primitive pair $(u_0, v_0)$ annihilated by the primitive perpendicular row $(v_0, -u_0)$, while $(0,0)$ is annihilated by any primitive row. Taking $\mathcal{K}_{F,n}$ to be the finite set of fixed fields of kernels of all surjections $\Gal(M_{\mathrm{cyc}}/F) \twoheadrightarrow C_n$ and applying this to $\Frob_\fp(M_{\mathrm{cyc}}/F)$ for every $\fp$ unramified in $M_{\mathrm{cyc}}$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Fix $0 < g < \delta = \frac{1}{100b}$. Since $\frac{1}{2} - g > \frac{1}{2} - \delta = \theta$, we may pick a real exponent $a$ satisfying
\[
  \frac{1}{1/2 - g} < a < \frac{1}{\theta},
\]
and set $T := (\log X)^a$. Applying Proposition~\ref{prop:p3-supply} and Lemma~\ref{lem:p3-cyclic} (omitting the finitely many primes ramified in $M_{\mathrm{cyc}}$), the pigeonhole principle selects one cyclic degree-$n$ extension $K \in \mathcal{K}_{F,n}$ (possibly depending on $T$, with all constants uniform over the finite list $\mathcal{K}_{F,n}$) that splits completely at least $N_0 \gg_{F,n} T / \log T$ of the chosen degree-one primes $\fp$ of $F$ with $T/100 < \N_{F/\Q}(\fp) \le T$ and $T^\theta$-smooth $\N_{F/\Q}(\fp) - 1$.

Above each such split prime $\fp$, fix one degree-one prime $w$ of $K$. Let $\cU$ be the image of the global unit group $\OO_K^\times$ in $\prod_w (\OO_K/w)^\times$. For each $w$, the residue unit group $(\OO_K/w)^\times \cong \F_p^\times$ has order $p - 1 \le T$ with all prime divisors $\le T^\theta$, so the exponent of $\cU$ divides $\prod_{q \le T^\theta\text{ prime}} q^{\lfloor \log T / \log q \rfloor}$. By Dirichlet's unit theorem, $\OO_K^\times$ is finitely generated of rank $< nb$, whence
\[
  \log|\cU| \ll_{F,n} \sum_{q \le T^\theta} \log T \ll_{F,n} T^\theta \log T = o\!\left(\frac{\log X}{\log T}\right)
\]
because $a\theta < 1$. Greedily select a subset $\cJ$ of at most $\lfloor \log_2|\cU| \rfloor$ coordinates on which $\cU$ projects injectively (at each step, as long as the projection has nontrivial kernel, pick a coordinate nontrivial on that kernel, at least halving its size).

Write $\Delta_{K/F} := \N_{F/\Q}(\operatorname{Disc}(K/F)) = \N_{K/\Q}(\mathfrak{D}_{K/F})$ for the absolute norm of the relative discriminant ideal of $K/F$ (equivalently, the norm of the relative different ideal $\mathfrak{D}_{K/F}$), and set
\[
  s := \left\lfloor \frac{\log(X/\Delta_{K/F})}{\log T} \right\rfloor - |\cJ| \sim \frac{\log X}{\log T}.
\]
For sufficiently large $X$, we have $1 \le s \le N_0 / 2$ (in particular, $s \ge 1$, so the chosen set of primes outside $\cJ$ is nonempty). Let $N_1 := N_0 - |\cJ| \gg_{F,n} T/\log T$ be the number of remaining primes outside $\cJ$. Choose any $s$-element subset $I$ of these $N_1$ primes, and for each $w \in I$ prescribe any nontrivial character $\chi_w$ of $(\OO_K/w)^\times$ (there are $p - 2 \ge T/200$ choices per prime for large $T$). Because $\cU$ embeds into $\prod_{w \in \cJ} (\OO_K/w)^\times$ and every character of a subgroup of a finite abelian group extends to the whole group, there exists a character on $\prod_{w \in \cJ} (\OO_K/w)^\times$ cancelling the product $\prod_{w \in I} \chi_w$ on $\cU$. By the exact sequence for the ordinary ray class group of modulus $\mathfrak{m} = \prod_{w \in I \cup \cJ} w$ and a second character extension, this local tuple extends to a finite-order ray-class character $\chi$ of $G_K$ whose conductor divides $\mathfrak{m}$. Regardless of whether the conductor drops at any auxiliary prime in $\cJ$, the support $I$ and the local restrictions $(\chi_w)_{w \in I}$ are uniquely recovered from $\chi$.

Thus distinct pairs $(I, (\chi_w)_{w \in I})$ yield distinct characters $\chi$, numbering at least
\[
  \binom{N_1}{s} \left(\frac{T}{200}\right)^s
  \ge \left(\frac{N_1}{s} \cdot \frac{T}{200}\right)^s
  = \exp\!\Bigl(s\bigl(2\log T - \log s - O_{F,n}(\log\log T)\bigr)\Bigr)
  = X^{2 - 1/a - o(1)},
\]
using $s \sim \log X / \log T$, $N_1 \gg_{F,n} T/\log T$, and $\log s \sim \log\log X$.

Finally, consider $V_\chi := \Ind_K^F \chi$. Each $w \in I$ has absolute residue degree $1$ and is unramified over $F$, so its decomposition group in $\Gal(K/F)$ is trivial; moreover, no second prime above the same rational prime $p$ appears in $\mathfrak{m}$. Because $s \ge 1$, the set $I$ is nonempty, so every nonidentity element of $\Gal(K/F)$ moves $\ff(\chi)$. The $n$ conjugates of $\chi$ under $\Gal(K/F)$ are therefore pairwise distinct and permuted transitively, so by Mackey's criterion $V_\chi$ is irreducible of dimension $n$, and at most $n$ characters $\chi$ induce the same isomorphism class $V_\chi$. By the conductor-induction formula,
\[
  q(V_\chi) = \Delta_{K/F}\,\N_{K/\Q}(\ff(\chi)) \le \Delta_{K/F}\, T^{s + |\cJ|} \le X.
\]
Since $2 - \frac{1}{a} > \frac{3}{2} + g$, dividing by $n$ gives $\Airr(X) \gg_{F,n,g} X^{3/2+g}$.
\end{proof}

\section{Proof of the Main Density Theorems and Distinct $L$-Series}\label{sec:densities}

We now combine Theorems~\ref{thm:fields}, \ref{thm:upper}, and~\ref{thm:lower} to prove Theorem~\ref{thm:density} in full. Figure~\ref{fig:exponent-gap} displays the resulting conductor-exponent gap uniting Theorems~\ref{thm:upper} and~\ref{thm:lower}.

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[>=Latex, font=\footnotesize]
  \begin{scope}
    \node[font=\small\bfseries, anchor=south] at (3.25, 4.55) {(a) Conductor-count exponents (fixed $F,n$)};
    \fill[black!10!white, draw=black!45!white, dashed] (0, 3.15) rectangle (3.0, 3.95);
    \fill[red!22!white, postaction={pattern=north west lines, pattern color=red!55!black}, draw=red!65!black, line width=0.8pt]
      (3.0, 3.15) rectangle (6.45, 3.95);
    \node[font=\scriptsize, text=black!72, align=center] at (1.5, 3.55) {Possible range (?)\\($\le 3/2$)};
    \node[font=\scriptsize\bfseries, text=red!60!black, fill=white, fill opacity=0.94, text opacity=1,
          draw=red!55!black, line width=0.4pt, rounded corners=1.2pt, inner sep=1.8pt, align=center] at (4.72, 3.55)
      {EXCLUDED\\[-1pt]{\tiny (Thm.~\ref{thm:upper})}};
    \node[anchor=south west, font=\scriptsize\bfseries] at (0, 4.02) {Self-dual $S(X)$ \& non-unique line systems};

    \fill[red!20!white, postaction={pattern=north west lines, pattern color=red!50!black}, draw=red!60!black, line width=0.75pt]
      (0, 0.75) rectangle (3.45, 1.55);
    \fill[black!10!white, draw=black!45!white, dashed] (3.45, 0.75) rectangle (6.0, 1.55);
    \fill[red!22!white, postaction={pattern=north west lines, pattern color=red!55!black}, draw=red!65!black, line width=0.75pt]
      (6.0, 0.75) rectangle (6.45, 1.55);
    \draw[green!50!black, line width=1.8pt] (3.45, 0.68) -- (3.45, 1.62);
    \node[font=\scriptsize, text=red!60!black, fill=white, fill opacity=0.94, text opacity=1,
          draw=red!50!black, line width=0.4pt, rounded corners=1.2pt, inner sep=1.8pt, align=center] at (1.72, 1.15)
      {Excluded below\\[-1pt]{\tiny (Thm.~\ref{thm:lower})}};
    \node[font=\scriptsize, text=black!72, align=center] at (4.72, 1.15) {Open range (?):\\$[\frac{3}{2}+\frac{1}{100b},\, 2]$};

    \draw[dotted, green!45!black, line width=0.75pt] (3.0, 2.28) -- (3.0, 3.15);
    \draw[dotted, green!45!black, line width=0.75pt] (3.45, 2.28) -- (3.45, 3.15);

    \node[anchor=south west, font=\scriptsize\bfseries] at (0, 1.72)
      {Irreducibles $\Airr(X)$ and all classes $A(X)$};

    \draw[green!45!black, line width=1.25pt, <->] (3.0, 2.68) -- (3.45, 2.68);
    \node[right, font=\scriptsize\bfseries, text=green!38!black] at (3.55, 2.68) {Proved gap $c < \frac{1}{100b}$};

    \draw[->, thick] (0, 0.40) -- (6.65, 0.40);
    \foreach \x/\lbl in {0/{$1$}, 3.0/{$3/2$}, 6.0/{$2$}} {
      \draw (\x, 0.40) -- (\x, 0.30);
      \node[below, font=\footnotesize] at (\x, 0.28) {\lbl};
    }
    \node[font=\scriptsize] at (3.25, -0.28) {Growth exponent $\alpha$ (sketch: gap magnified; exact curve in \textup{(b)})};
  \end{scope}

  \begin{scope}[xshift=8.25cm]
    \node[font=\small\bfseries, anchor=south] at (3.0, 4.55) {(b) Proved saving $c$ vs.\ degree $b = [F:\Q]$};

    \fill[black!8!white]
      (0.5, 3.50) -- (1.0, 2.467) -- (1.5, 1.95) -- (2.5, 1.433) -- (3.5, 1.175) -- (4.5, 1.02) -- (5.5, 0.917)
      -- (5.5, 4.02) -- (0.5, 4.02) -- cycle;

    \fill[green!35!white, postaction={pattern=north east lines, pattern color=green!55!black}]
      (0.5, 0.40) -- (0.5, 3.50) -- (1.0, 2.467) -- (1.5, 1.95) -- (2.5, 1.433) -- (3.5, 1.175) -- (4.5, 1.02) -- (5.5, 0.917)
      -- (5.5, 0.40) -- cycle;

    \draw[green!45!black, line width=1.2pt, dashed]
      plot[domain=1:6, samples=60] ({0.5 + (\x - 1.0)}, {0.40 + 3.1/\x});

    \node[fill=white, fill opacity=0.94, text opacity=1, draw=green!45!black, rounded corners=1.5pt,
          inner sep=2.2pt, font=\scriptsize\bfseries, text=green!35!black, align=center] at (2.42, 0.72)
      {Proved for ALL $n \ge 1$};
    \node[font=\scriptsize, text=black!65, align=center] at (4.10, 3.30)
      {\textbf{?} Larger general savings\\open (Conj.~\ref{conj:sharp})};
    \node[anchor=west, font=\scriptsize, text=green!38!black, align=left] at (1.78, 2.22)
      {$c = \dfrac{1}{100b}$\\[-1pt]{\tiny (strict upper edge)}};

    \draw[->, thick] (0.5, 0.40) -- (5.90, 0.40) node[right, font=\scriptsize] {$b$};
    \draw[->, thick] (0.5, 0.40) -- (0.5, 4.15) node[above, font=\scriptsize] {$c$};
    \foreach \b in {1,2,3,4,5,6} {
      \draw ({0.5 + (\b - 1.0)}, 0.40) -- ({0.5 + (\b - 1.0)}, 0.30);
      \node[below, font=\footnotesize] at ({0.5 + (\b - 1.0)}, 0.28) {$\b$};
    }
    \foreach \y/\lbl in {0.40/{$0$}, 1.95/{$0.005$}, 3.50/{$0.01$}} {
      \draw (0.5, \y) -- (0.4, \y);
      \node[left, font=\scriptsize] at (0.38, \y) {\lbl};
    }
    \foreach \b in {1,2,3,4,5,6} {
      \fill[white, draw=green!45!black, line width=0.9pt] ({0.5 + (\b - 1.0)}, {0.40 + 3.1/\b}) circle (2.0pt);
    }
    \node[font=\scriptsize] at (3.1, -0.28) {Number field degree $b = [F:\Q]$};
  \end{scope}
\end{tikzpicture}%
}
\caption{Quantitative mechanism behind Theorem~\ref{thm:density}. \textup{(a)} For fixed $F$ and $n$, Theorem~\ref{thm:upper} excludes exponents above $3/2$ for self-dual representations and irreducibles without a unique transitive line system (red), while Theorem~\ref{thm:lower} forces $\Airr(X)$ strictly above $3/2 + g$ for every $g < \frac{1}{100b}$ (with $\Airr(X)$ and $A(X)$ bounded above by $O(X^{2+\varepsilon})$), opening a guaranteed power-saving gap. \textup{(b)} Exact linear-scale plot of the uniform dimension-independent saving $0 < c < \frac{1}{100b}$ proved for arbitrary number fields $F$ (hatched green; open circles indicate strict inequality at the upper boundary $c = \frac{1}{100b}$, while larger savings remain open for general non-abelian bases; abelian bases $F/\Q$ already allow larger exponents via Ambrose~\cite{Amb14}).}
\label{fig:exponent-gap}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:density}]
Fix $F$ of degree $b = [F:\Q]$, $n \ge 1$, and $0 < c < \frac{1}{100b}$. Choose $g$ strictly between $c$ and $\frac{1}{100b}$, and set $\varepsilon := g - c > 0$. Since $A(X) \ge \Airr(X)$ and $\Sirr(X) \le S(X)$, Theorems~\ref{thm:upper} and~\ref{thm:lower} immediately yield
\[
  \max\!\left\{\frac{S(X)}{A(X)},\; \frac{\Sirr(X)}{\Airr(X)}\right\}
  \le \frac{S(X)}{\Airr(X)} \ll_{F,n,c} \frac{X^{3/2 + \varepsilon}}{X^{3/2 + g}} = X^{-c},
\]
proving~\eqref{eq:density-rep} (including direct sums in $A(X)$ and $S(X)$). By the exact same division, the fraction of irreducibles with $q(V) \le X$ lacking a unique transitive system of lines is $O_{F,n,c}(X^{-c})$.

We now establish~\eqref{eq:density-L} for distinct absolute Artin $L$-series. For any $n$-dimensional Artin representation $V$ of $G_F$, put $\widetilde{V} = \Ind_F^\Q V$. By Artin induction invariance, $L(s, V) = L(s, \widetilde{V})$. If two representations $V_1, V_2$ satisfy $L(s, V_1) = L(s, V_2)$, then the Dirichlet series $L(s, \widetilde{V}_1)$ and $L(s, \widetilde{V}_2)$ coincide; equating Euler factors shows that $\widetilde{V}_1$ and $\widetilde{V}_2$ have the same Frobenius traces at all but finitely many rational primes. By the Chebotarev density theorem in a common finite Galois quotient and semisimplicity, it follows that $\widetilde{V}_1 \cong \widetilde{V}_2$ over $\Q$.

Consequently, for fixed $F$ and $n$, the isomorphism class $[\widetilde{V}]$ is uniquely determined by $L(s, V)$. In particular, both the conductor norm $q(V) = \Delta_F^{-n} q(\widetilde{V})$ and the contragredient series $L(s, V^\vee) = L(s, \widetilde{V}^\vee)$ depend only on $L(s, V)$, so the cutoff $q(V) \le X$ and the self-duality test $L(s, V) = L(s, V^\vee)$ are well defined on the set of distinct absolute Artin $L$-series. Moreover:
\begin{itemize}
  \item Every self-dual series $L(s, V) = L(s, V^\vee)$ forces $\widetilde{V} \cong \widetilde{V}^\vee$, so $\widetilde{V}$ is exceptional; hence $S^{\cL}(X)$ (and therefore $\Sirr^{\cL}(X)$) is bounded above by the exceptional count~\eqref{eq:p2-sqfull}, giving $S^{\cL}(X) \ll_{F,n,\varepsilon} X^{3/2+\varepsilon}$.
  \item Because $[V] \mapsto [\widetilde{V}]$ has fibers of size at most $2^m$ (Section~\ref{subsec:p2-red}), the map $[V] \mapsto L(s,V)$ also has fibers of size at most $2^m$; hence $A^{\cL}(X) \ge \Airr^{\cL}(X) \ge 2^{-m}\Airr(X) \gg_{F,n,g} X^{3/2+g}$.
\end{itemize}
Dividing the two bounds with $\varepsilon = g - c$ proves~\eqref{eq:density-L} (without claiming that $V$ itself is self-dual whenever $L(s, V) = L(s, V^\vee)$, nor requiring uniqueness of $V$ over an intermediate base field).
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:density} resolves the open cases left by Rohrlich~\cite{Roh13,Roh15} and Karnataki~\cite{Kar17}: over every fixed number field $F$ and in every fixed positive dimension $n$, self-dual Artin representations---whether counted among all classes, among irreducibles, or by distinct absolute Artin $L$-series---vanish with a dimension-independent power saving $X^{-c}$ for every $0 < c < \frac{1}{100[F:\Q]}$. At the same time, our proof separates the arithmetic and analytic ingredients: Theorem~\ref{thm:fields} and Theorem~\ref{thm:upper} depend solely on the recent unrefereed preprint on the bounded-degree truncated Vojta inequality~\cite{OAI-Vojta} (providing a direct qualitative derivation of fixed-ramification field counting distinct from Alp\"oge's earlier explicit announcement~\cite{Alp26}), whereas the recent unrefereed Dedekind zeta zero preprint~\cite{OAI-ERH} enters only in Section~\ref{sec:part3} over the cyclotomic extensions $F(\zeta_\ell)$ (and is already dispensable unconditionally for $[F:\Q] \le 4$ by Bombieri--Vinogradov and Murty--Petersen~\cite[Corollary~4.2]{MP13}; see Remark~\ref{rem:p3-bv}).

Three natural limitations of our method immediately point to open problems. First, as observed in Remark~\ref{rem:p3-bv}, the Dedekind ERH input in Proposition~\ref{prop:p3-supply} is used solely to control an average of degree-one primes of $F$ with $p \equiv 1 \pmod{\ell}$ up to $\ell \le T^{1/2-\delta}$; while Murty--Petersen~\cite[Corollary~4.2]{MP13} already covers $[F:\Q] \le 4$ unconditionally, removing Input~B for general bases of degree $[F:\Q] \ge 5$ would leave the entire density theorem resting on Input~A alone:

\needspace{5\baselineskip}
\begin{openquestion}[Eliminating Dedekind ERH]\label{oq:remove-erh}
Can one establish an unconditional Bombieri--Vinogradov-type average of level arbitrarily close to $\tfrac{1}{2}$ for degree-one primes of an arbitrary number field $F$ of degree $[F:\Q] \ge 5$ in the congruence class $p \equiv 1 \pmod{\ell}$, thereby making Theorem~\ref{thm:lower} unconditional in all degrees and removing the Dedekind zeta zero hypothesis from Theorem~\ref{thm:density}?
\end{openquestion}

Second, our upper bound $A(X) \ll_{F,n,\varepsilon} X^{2+\varepsilon}$ and self-dual bound $S(X) \ll_{F,n,\varepsilon} X^{3/2+\varepsilon}$ in Theorem~\ref{thm:upper} leave a potential ratio saving as large as $X^{-1/2+\varepsilon}$, whereas our uniform general-field lower bound $\Airr(X) \gg_{F,n,g} X^{3/2+g}$ attains only $g < \frac{1}{100[F:\Q]}$, missing the endpoint and decaying inversely with $[F:\Q]$ (although for abelian bases $F/\Q$, Ambrose's stronger smoothness range~\cite{Amb14} feeds into Section~\ref{subsec:p3-induce} to yield larger savings). Over $\Q$ in dimension $n = 2$, Rohrlich's asymptotics~\cite[Theorems~1--2]{Roh15} show that irreducible monomial (dihedral-type) representations grow asymptotically as $\kappa X^2$ while irreducible orthogonal (dihedral-image, self-dual) representations grow as $\lambda X^{3/2}$, giving $\Airr(X) \gg X^2$ and $\Sirr(X) \gg X^{3/2}$ matching the upper-bound exponents of Theorem~\ref{thm:upper}. Over a general non-abelian number field $F$, our unit-cancellation mechanism in Section~\ref{subsec:p3-induce} would reach $X^{2 - \varepsilon}$ whenever degree-one primes with $T^\theta$-smooth predecessors have positive density for arbitrarily small $\theta > 0$ (consistent with Zelinsky's bound $A(X) = o(X^2)$ for $n = 1$ when $F$ has infinite unit group~\cite[Proposition~8]{Roh13}). For $n = 1$ over $\Q$, Rohrlich~\cite[p.~456]{Roh13} already obtained the stronger saving $S(X)/A(X) \sim \pi^2/(3X)$. This motivates predicting a uniform $X^{-1/2+\varepsilon}$ power saving across all $(F, n)$:

\needspace{5\baselineskip}
\begin{conjecture}[Uniform $X^{-1/2+\varepsilon}$ Power Saving]\label{conj:sharp}
For every fixed number field $F$, every integer $n \ge 1$, and every $\varepsilon > 0$, the total and irreducible Artin representation counts satisfy $A(X) \ge \Airr(X) \gg_{F,n,\varepsilon} X^{2-\varepsilon}$, and consequently \textup{(}given Theorem~\ref{thm:upper}\textup{)} both $S(X)/A(X)$ and $\Sirr(X)/\Airr(X)$ are $O_{F,n,\varepsilon}(X^{-1/2+\varepsilon})$.
\end{conjecture}

Third, our deduction of Theorem~\ref{thm:fields} from Input~A is purely qualitative: because the degree $m_{\mathrm{deg}}$ of the excluded locus $Z$ in~\eqref{eq:input-vojta} is not bounded explicitly, the proof produces no explicit dependence of the implied constant in $O_{d_0,\varepsilon}(M^\varepsilon)$ on $(d_0, \varepsilon)$, in contrast to the explicit tower constants announced in~\cite{Alp26}. Exact leading asymptotics for self-dual irreducibles and fixed-ramification-support orderings also remain open. Making the Vojta deduction effective remains an attractive problem:

\needspace{5\baselineskip}
\begin{openquestion}[Effective Constants from Truncated Vojta]\label{oq:effective-vojta}
Given an effective form of the bounded-degree truncated Vojta inequality with explicit control over the degree of the exceptional locus $Z$, can the multi-field translated-box method of Section~\ref{sec:part1} be made completely effective to yield explicit constants in Theorem~\ref{thm:fields} and Corollary~\ref{cor:field-conseq}?
\end{openquestion}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}